\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,67,103}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Extremal cover times, hitting times and Kemeny's constant on regular graphs},
  pdfauthor={Wren Aquila},
  pdfsubject={Open Problem 6.14 of Aldous and Fill},
  pdfkeywords={random walk, regular graph, cover time, effective resistance, Kemeny's constant}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\one}{\mathbf 1}
\newcommand{\rn}{\rho_n}
\newcommand{\dn}{D_n}
\newcommand{\eps}{\varepsilon}
\newcommand{\En}{\mathcal E_n}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bookpage}{\href{https://www.stat.berkeley.edu/~aldous/RWG/book.pdf\#page=217}{p.~217}}
\title{\vspace{-2.4em}\bfseries Extremal cover times, hitting times and\\
Kemeny's constant on regular graphs}
\author{Wren Aquila}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For simple random walk on connected regular graphs of order $n$, we
determine the leading terms on lines 3--5 of Aldous and Fill's Open
Problem 6.14. Divided by
$n^2$, the maxima for cover and return, worst-start cover and best-start
cover tend to $3/2,15/16,3/4$ for even $n$ and $1,5/8,1/2$ for odd $n$.
Lluis Eriksson had already found the leading terms on line 3.
Our proof is independent.
For Kemeny's constant on line 6 we prove sharp upper bounds with leading
coefficients $1/4$ for even $n$ and $1/6$ for odd $n$. The even-order
upper bound had already appeared in a note by Adri\'an V\'azquez Velasco.
Eriksson has independently obtained both constants. Zixuan He had already disproved
line 6 at odd orders and obtained the lower bound $1/6$ from odd cycles.
We give an independent second proof of He's odd-order hitting-time
constant $1/2$. The argument combines a bound for inserting targets into
a resistance tour with local times to control the omitted vertices.
Cut parity determines which parts of the tour need only one traversal.
\end{abstract}
\begin{center}\small
\end{center}

\section{The problem and the results}\label{intro}

For $n\ge3$ let $\mathcal G_n$ be the class of connected simple undirected regular
graphs on $n$ vertices. The degree $d$ may depend on the graph. At each
step the walk chooses a neighbor uniformly. Write $T_y=\inf\{j\ge0:X_j=y\}$,
$C=\max_y T_y$ and $C^+=\inf\{j\ge C:X_j=X_0\}$. Thus the initial vertex
counts as visited and the return in $C^+$ is to that vertex. Put
\[
 \tau^*=\max_{x,y}(\E_x T_y+\E_y T_x),\qquad
 \tau_0=\frac1{n^2}\sum_{x,y}\E_xT_y,\qquad
 \tau_2=\frac1{1-\lambda_2(P)},
\]
where $\lambda_2(P)$ is the second largest eigenvalue of the transition
matrix in algebraic order. Here $\tau_0$ equals Kemeny's constant
$K=n^{-1}\sum_y\E_xT_y$ for every $x$.

Aldous and Fill \cite[Open Problem 6.14, \bookpage]{AF} ask the following
question. We reproduce the seven lines in their original order.
\begin{quote}
\raggedright
\textbf{Open Problem 6.14}\quad \emph{Prove the conjectures that, over
the class of regular \mbox{$n$-vertex graphs}}
\[
\begin{aligned}
 \max\max_{i,j} E_iT_j &\sim \tfrac34 n^2\\
 \max \tau^* &\sim \tfrac32 n^2\\
 \max\max_v E_v C^+ &\sim \tfrac32 n^2\\
 \max\max_v E_v C &\sim \tfrac{15}{16}n^2\\
 \max\min_v E_v C &\sim \tfrac34 n^2\\
 \max\tau_0 &\sim \tfrac14 n^2\\
 \max\tau_2 &\sim \tfrac{3}{2\pi^2}n^2
\end{aligned}
\]
\end{quote}

\newpage
The outer maximum on each line ranges over $\mathcal G_n$. In particular
the fifth line asks how large the expected cover time can be when one
chooses the best start \emph{within} each graph. The conjectured values
come from the cubic necklace of \cite[Example 5.13]{AF}. Since $nd$ is
even, no graph of odd order can be cubic.

Our results for Open Problem 6.14 are the sharp cover-time
asymptotics on lines 3--5 at both parities and the sharp upper bounds
on line 6, with coefficients $1/4$ for even orders and $1/6$ for odd
orders. Lluis Eriksson \cite{ErikssonC} found the leading terms on
line 3 before us. We obtained our proof independently, without
knowledge of that paper. A note by Adri\'an V\'azquez Velasco \cite{VVp} dated
17 December 2026 already gives the even-order upper bound on line 6.
Our proof is independent of that note.
Eriksson \cite{ErikssonK} has independently obtained both constants on
line 6. To our knowledge the results on
lines 4 and 5 are new. We include the known hitting-time coordinate
because it follows from the same estimates.

For a graph $G$ put
\[
 Q(G)=\left(\max_x\E_x C^+,\ \max_x\E_x C,\ \min_x\E_x C,\ K,\
             \max_{x,y}\E_x T_y\right),\qquad
 v_*=\left(1,\tfrac58,\tfrac12,\tfrac16,\tfrac12\right).
\]
All vector inequalities and maxima below are coordinatewise.

\begin{thm}\label{main}
Uniformly for $G\in\mathcal G_n$ as $n\to\infty$,
\begin{equation}\label{upper}
 \frac{Q(G)}{n^2}\le c_d v_*+o(1),\qquad
 c_d=\begin{cases}
        d/(d-1)&d\text{ odd},\\
        1&d\text{ even}.
     \end{cases}
\end{equation}
The maxima satisfy
\begin{equation}\label{orders}
 \frac{1}{n^2}\max_{G\in\mathcal G_n}Q(G)=c_*(n)v_*+o(1),\qquad
 c_*(n)=\begin{cases}3/2&n\text{ even},\\1&n\text{ odd}.\end{cases}
\end{equation}
On each parity there is a family attaining all five leading terms
simultaneously. For each fixed odd $d\ge3$ the bound in \eqref{upper}
is also sharp simultaneously through even orders at that degree.
\end{thm}

The table gives the leading coefficients of $n^2$ in the book's order.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}clccl@{}}
\toprule
Line & Quantity on $G$ & Even $n$ & Odd $n$ & Results and sources\\
\midrule
1 & $\max_{x,y}\E_xT_y$ & $3/4$ & $1/2$ & Zhu (even), He (both)\\
2 & $\tau^*$ & $3/2$ & $1$ & Zhu (even), Huang, Liao and Tang (both)\\
3 & $\max_x\E_x C^+$ & $3/2$ & $1$ & Eriksson, Theorem~\ref{main}\\
4 & $\max_x\E_x C$ & $15/16$ & $5/8$ & Theorem~\ref{main}\\
5 & $\min_x\E_x C$ & $3/4$ & $1/2$ & Theorem~\ref{main}\\
6 & $\tau_0=K$ & $1/4$ & $1/6$ & Theorem~\ref{main} (upper bounds), Breen et al.\ and He (necklace)\\
  & & & & He (odd-order gap and cycle lower bound)\\
  & & & & V\'azquez Velasco (even-order upper bound)\\
  & & & & Eriksson (both constants)\\
7 & $\tau_2$ & $3/(2\pi^2)$ & $1/\pi^2$ & Zhu, Abdi and Ghorbani\\
\bottomrule
\end{tabular}
\end{center}
Thus lines 3--6 hold along even orders. Along odd orders their constants
are $1,5/8,1/2,1/6$, respectively, each two thirds of the proposed
constant. Eriksson \cite[Theorem 1]{ErikssonC} had already found both
constants on line 3. Zixuan He \cite[Theorem 2]{He} had already shown the
failure of line 6 at odd orders. V\'azquez Velasco \cite{VVp} had
already given the even-order case of line 6. The last coordinate of
Theorem~\ref{main} gives an independent second proof of the odd-order
hitting result of He \cite[Theorem 1]{He}.

\subsection{Earlier results}

For line 1, Zhu \cite[Theorem 6.3]{Zhu} proved the all-orders upper bound
$3(n-1)(n+3)/4$ and the even-order maximum $3n^2/4+O(n)$.
Zixuan He \cite[Theorem 1]{He} obtained both leading terms, $3n^2/4$ for even
$n$ and $n^2/2$ for odd $n$, allowing the degree to vary. For the
upper bound at smaller degrees, He completes the subgraph between
two voltage levels to a regular graph and applies the commute-time
bound of Huang, Liao and Tang \cite[Theorem 1.2]{HLT}. Our proof
controls the distribution of the voltage on a limiting network,
as in \eqref{asym} and \eqref{directed}.

For line 2, Zhu \cite[Theorem 6.3]{Zhu} gave the even-order maximum
$3n^2/2+O(n)$.
Huang, Liao and Tang \cite[Theorem 1.2]{HLT} determined the exact
maximum on line 2 and all its maximizers for even $n\ge10$ and odd
$n\ge15$. For line 7, Zhu \cite[Theorem 1.4]{Zhu} gave both constants,
lower-order terms and uniqueness for sufficiently large orders. Abdi and
Ghorbani proved the sharp bound with equality to leading order on even
orders \cite[Corollary 1.7]{AG} and the sharp bound over even degrees
at least four \cite[Theorem 1.4]{AGII}. The latter gives the odd-order
answer together with the elementary cycle calculation.

For line 3, Eriksson \cite[Theorem 1]{ErikssonC} proved, in a
working paper dated 19 December 2026, that
$\max_{G\in\mathcal G_n}\max_x\E_x C^+$ is $(3/2+o(1))n^2$ for even
$n$ and $(1+o(1))n^2$ for odd $n$. Eriksson also found the limit of the
maximum over $d$-regular graphs divided by $n^2$ at each fixed $d\ge3$ and gave
an additive estimate uniform in $d\ge3$ \cite[Theorems~2 and~3]{ErikssonC}. Together
these give the cover-and-return case of Theorem~\ref{refine} in Appendix~\ref{degree}.
Eriksson's proof, like ours, uses local times along a crossing and a
repeated-copy argument for a resistance bound \cite[Lemmas~5 and~6]{ErikssonC}.

The finite tour estimate below draws on cyclic cover time as studied by
Coppersmith, Feige and Shearer \cite{CFS} and on Feige's use of spanning
trees weighted by commute times \cite{Feige}. See also
\cite[Theorem 6.15]{AF} for the bound $2n^2$ on worst-start cover time.

For line 6, put $K_n^*=\max_{G\in\mathcal G_n}K(G)$.
Zixuan He \cite[Theorem 2]{He} proved
\[
       \frac16\le\limsup_{\substack{n\to\infty\\n\ {\rm odd}}}
                 \frac{K_n^*}{n^2}\le\frac7{30}<\frac14 .
\]
The lower bound uses $K(C_n)=(n^2-1)/6$ for the cycle. The upper
bound already separates the odd-order maximum from the conjectured
value. We lower the upper bound on the limsup to $1/6$. The cycles
supply the matching liminf. A note of V\'azquez Velasco dated
17 December 2026 gives $K_n^*=(1/4+o(1))n^2$ for even $n$ and the
odd-order upper bound $7/30$ of the display \cite{VVp}. Companion
notes give $n^2/4+O(n)$ for the maximum of $K$ over the cubic graphs
in $\mathcal G_n$, $n$ even \cite{VVc}, and treat growing degree
\cite{VVg} (see Appendix~\ref{degree}).
Eriksson \cite[Theorem 1]{ErikssonK} has
independently obtained $K_n^*=(1/4+o(1))n^2$ for even $n$ and
$K_n^*=(1/6+o(1))n^2$ for odd $n$.

For $n=4k+2$, Breen et al.\ \cite[Example 2]{Breen} computed the exact
value on the cubic necklace,
\[
                 K=\frac{4n^3+3n^2-122n+216}{16n}.
\]
Zixuan He \cite[Theorem 2]{He} gave necklace examples with $K=n^2/4+O(n)$
for every sufficiently large even $n$. Our even-order upper bound
matches this leading term. Palacios, G\'omez and Del R\'io
\cite[Theorem 2]{PGR} used voltages to compute hitting
times on the necklace.
Kim et al.\ \cite[Section 5.1]{Kim} discuss the relation with the Kirchhoff
index and more general chains of regular graphs. We use the same convention
for $K$ as in the question, with zero time to hit the initial vertex.

\subsection{How the constants arise}

We measure times in units of $n^2$ and write $\rn$ for commute time in
these units. Its row mean $p_n$ accounts for the difference between
opposite hitting times. If $V_A$ is the last point discovered in a
target set $A$, subtracting the expected increase in $p_n$ from twice
the mean time to cover $A$ gives a cost $F_x(A)$ with a useful insertion
rule. In Section~\ref{insert} we bound this cost by half the length of
any closed $\rn$-tour through $x$ and $A$.

For example, on the complete graph a prescribed cyclic order of all
vertices costs $n(n-1)$ steps in expectation, since each specified
next vertex takes a geometric waiting time of mean $n-1$. The mean
cover time is only $(n-1)\sum_{j=1}^{n-1}1/j$, since with $j$ unseen
vertices the next discovery has probability $j/(n-1)$ per step.
Thus even a region of vanishing scaled resistance diameter can add
order one to the cost of a prescribed tour in scaled units.
Sections~\ref{localtimes}--\ref{transfersec}
show that one can choose finitely many targets so that their cost
approximates the full cost. The key fact is that on an almost additive
resistance segment a crossing usually supplies enough local time at all
interior marks to cover their small neighborhoods.

For $d=o(n)$ we decompose a compact limit into small balls with two
boundary points and a remainder of small length. Sections~\ref{tubesec}
and~\ref{networksec} produce a finite electrical network. Where we can
complete a ball to an even-regular graph we get a stronger resistance
bound. The other edges form an even subgraph and can be used just once
in a closed tour. The two finite resistance bounds used here are proved
in Appendix~\ref{cuts}.

On subsequences with $c_d\to c$, the three estimates in
Section~\ref{consequences} bound the full cost by $c$, the largest
increase of $p_n$ by $c/4$, and the mean pair commute time by $c/3$,
up to errors tending to zero. The first two give $(c+c/4)/2=5c/8$
for worst-start cover. Starting at a maximum of $p_n$ removes the
second term. The third bound gives $c/6$ for $K/n^2$.
Section~\ref{dense} treats degrees comparable to $n$ and
Section~\ref{finish} proves sharpness.

Appendix~\ref{spectral} recovers the known leading terms on lines 2
and 7. Appendix~\ref{degree} gives sharp constants at all degrees
$3\le d=o(n)$. Only the improvement for even degrees at least six uses
an external fixed-degree spectral theorem. Appendices~\ref{continuitysec}
and~\ref{rigidsec} prove continuity of the joint law of the two cover
times and describe the measured resistance spaces of near maximizers.

\section{Resistance and the cost of inserting a target}\label{insert}

\subsection{Time and energy}

We keep $T_y,C,C^+$ for the step counts in the statement. In the proof
write $H_y=T_y/n^2$, $h(x,y)=\E_x H_y$ and use $C_A,C_A^+$ for
the cover and cover-and-return times of $A$ \emph{divided by} $n^2$.
Explicitly $C_A=\max_{y\in A}H_y$ for nonempty $A$, and $C_A^+$
includes the first return to $x$ at or after $C_A$. Thus $C_V=C/n^2$
for $V=V(G)$. We also use $H_B=\min_{y\in B}H_y$
for first entry into a nonempty set. When the argument of $X$ is a
scaled time $t$ we mean the state after $\lfloor n^2t\rfloor$ steps,
or at original time $n^2t$ for the continuous-time version.

Let $R_G$ be effective resistance with unit resistors, $d_G$ graph
distance and $\mu_n$ the uniform probability on $V$. Set
\[
 \dn=\frac dn d_G,\qquad \rn=\frac dn R_G,\qquad
 p_n(x)=\int\rn(x,z)\,d\mu_n(z).
\]
For $\rn$ the edge conductances are $n/d$ and the energy is
\[
               \En(g)=\frac nd\sum_{uv\in E(G)}(g(u)-g(v))^2 .
\]
Each undirected edge occurs once. We recall the electrical formulas we
will need, with their normalizations. See also \cite[Chapter 3]{AF}. Let $L$ be the unit graph Laplacian
and $L^+$ its inverse on the orthogonal complement of the constants,
extended by zero on constants. For unit current from $a$ to $b$ a
potential solves $(n/d)Lv=e_a-e_b$. Hence
\[
 \rn(a,b)=\frac dn(e_a-e_b)^T L^+(e_a-e_b),\qquad
 v(z)=\frac{\rn(a,b)+\rn(b,z)-\rn(a,z)}2
 \quad (v(b)=0).
\]
The second formula follows by polarization. The maximum principle gives
$0\le v\le\rn(a,b)$, proving the triangle inequalities for $\rn$.
The formula then gives $|v(z)-v(w)|\le\rn(z,w)$. For $a\ne b$ harmonicity
and the two boundary values give
\begin{equation}\label{volt}
 \Prob_z(H_a<H_b)\rn(a,b)
     =\tfrac12\big(\rn(a,b)+\rn(b,z)-\rn(a,z)\big).
\end{equation}
The voltage has energy $\rn(a,b)$. Pairing it with $g$ in the energy
inner product gives $g(a)-g(b)$, so
\begin{equation}\label{dir}
                  (g(a)-g(b))^2\le \rn(a,b)\En(g).
\end{equation}
Equality holds for the voltage. This proves the Dirichlet principle
used below and implies that adding edges or identifying vertices can
only decrease resistances. Equivalently, the current minimizes flow
energy among unit flows between the two poles. Indeed the difference of
two such flows is divergence free and is orthogonal to a voltage current
in the inner product weighted by edge resistances, by summation by parts.
A unit flow along a shortest path gives $\rn\le\dn$.

The unscaled mean hitting vector $w(z)=\E_z T_y$ satisfies
$Lw=d\one-dn e_y$. First-step analysis gives the entries off $y$ and
the column sums fix the last entry. Applying $L^+$ and using $w(y)=0$
gives $h(x,y)=(d/n)(L^+_{yy}-L^+_{xy})$. Since $L^+\one=0$,
$p_n(y)-p_n(x)=(d/n)(L^+_{yy}-L^+_{xx})$. Consequently
\begin{equation}\label{hit}
 \begin{aligned}
 h(x,y)+h(y,x)&=\rn(x,y),\\
 2h(x,y)&=\rn(x,y)+p_n(y)-p_n(x),\\
 \frac{K}{n^2}&=\tfrac12\iint\rn(x,y)\,d\mu_n(x)d\mu_n(y).
 \end{aligned}
\end{equation}
For the last identity average the second over $y$ for fixed $x$. The
two terms involving $p_n(x)$ cancel. This proves independence of $x$,
and also gives $K=d\,\mathrm{Kf}(G)/n$ if $\mathrm{Kf}$ denotes the
sum of $R_G$ over unordered pairs.

\subsection{Marginal costs}

Fix a start $x$ and put $V_A=X_{C_A}$. For the empty set take
$C_\varnothing=C_\varnothing^+=0$ and $V_\varnothing=x$. We can adjoin
$x$ to any target set without changing either time or the last point.
Define
\begin{equation}\label{F}
 \begin{aligned}
 F_x(A)&=2\E_x C_A-\E_x[p_n(V_A)-p_n(x)]\\
       &=2\E_x C_A^+-\E_x\rn(x,V_A).
 \end{aligned}
\end{equation}
Indeed the mean remaining time at $C_A$ is $h(V_A,x)$, so the second
line follows from \eqref{hit}. We have $F_x(\{y\})=\rn(x,y)$.
Write $\Delta_x(S\mid A)=F_x(A\cup S)-F_x(A)$.

\begin{lem}\label{marg}
The function $F_x$ is increasing and submodular. For nonempty
$B\subseteq A\cup\{x\}$ and arbitrary $S$,
\begin{equation}\label{joint}
 \Delta_x(S\mid A)\le \max_{u\in B}\Delta_u(S\mid B).
\end{equation}
In particular, for $a,b\in A\cup\{x\}$, possibly equal,
\begin{equation}\label{ins}
 \Delta_x(\{y\}\mid A)
  \le\tfrac12\big(\rn(a,y)+\rn(b,y)-\rn(a,b)\big).
\end{equation}
\end{lem}
\begin{proof}
If $y$ has been visited by $C_A$, adjoining it changes nothing.
Otherwise the last vertex changes from $V_A$ to $y$. Conditional on
the history up to $C_A$ the added mean cost is
$2h(V_A,y)-p_n(y)+p_n(V_A)=\rn(V_A,y)$. Thus
\begin{equation}\label{margid}
 \Delta_x(\{y\}\mid A)=
          \E_x\big[\one_{\{C_A<H_y\}}\rn(V_A,y)\big]\ge0.
\end{equation}

For diminishing returns compare this expression with the one after
adjoining $z$ to $A$. Histories where $y$ has been seen still contribute
zero. When $z$ has been seen at $C_A$ the contribution stays the same.
If both are unseen and $z\ne y$, apply the strong Markov property at
$C_A$. From $v=V_A$ we now receive
\[
 \Prob_v(H_z<H_y)\rn(z,y)
   =\tfrac12\big(\rn(v,y)+\rn(z,y)-\rn(v,z)\big)\le\rn(v,y)
\]
by \eqref{volt} and the triangle inequality. If $z=y$ the new contribution
is zero. Iteration proves submodularity.

Add the elements of $S$ in a fixed order, first with initial set
$A\cup\{x\}$ and then with initial set $B$. Comparison at each insertion
bounds $\Delta_x(S\mid A)$ by $\Delta_x(S\mid B)$. Stop at $H_B$,
write $u=X_{H_B}$ and let $S_0$ be the elements of $S$ unseen by that
time. The two covers in the latter difference both include this prefix.
In the first expression of \eqref{F}, split each potential difference at
$p_n(u)$. The prefix contributes $2H_B-p_n(u)+p_n(x)$ in both terms.
The only member of $B$ seen so far is $u$, which already counts at the
new start. The conditional remaining difference is thus
$\Delta_u(S_0\mid B)$. Monotonicity bounds it by $\Delta_u(S\mid B)$,
proving \eqref{joint}.

For $B=\{a,b\}$, start at $a$. When $a\ne b$ and $y\notin B$,
\eqref{margid} gives $\Prob_a(H_b<H_y)\rn(b,y)$, exactly the right side
of \eqref{ins} by \eqref{volt}. The answer is the same from $b$.
If $y\in B$ both sides vanish, and for $a=b$ the singleton formula
applies. This proves \eqref{ins}.
\end{proof}

\begin{cor}\label{tour}
If a closed list of vertices visits $x$ and all of $A$, then $F_x(A)$
is at most half the sum of the $\rn$-distances between successive
vertices, including the closing step.
\end{cor}
\begin{proof}
Rotate the list to start at $x$ and shortcut repetitions and unneeded
vertices by the triangle inequality. Starting with just $x$, insert the
other vertices in any order, keeping the cyclic order they have in the
list. The increase of half the length on inserting $y$ between $a$ and
$b$ is exactly the right side of \eqref{ins}. For the first insertion
$a=b=x$. Sum from $F_x(\{x\})=0$.
\end{proof}

The half length is the expected time to enforce the prescribed cyclic
order, since the successive hitting means in \eqref{hit} telescope.
In particular a doubled tree of total commute weight $W$ before doubling
gives
\[
 F_x(A)\le W,\qquad
 2\E_x C_A^+\le W+\max_{y\in A\cup\{x\}}\rn(x,y).
\]
On the $n$-cycle all adjacent commute distances are equal and minimal,
so the cyclic order costs a fraction $n/(2(n-1))$ of the doubled
spanning tree bound. The insertion argument also works for any finite
irreducible reversible chain. Indeed take the conductances
$\pi_i P_{ij}$ for $i\ne j$, with $\pi$ stationary. The Laplacian
equation for unscaled hitting times is then $Lw=\pi-e_y$.
Solving with $w(y)=0$ gives
$w(x)=L^+_{yy}-L^+_{xy}+(L^+\pi)_x-(L^+\pi)_y$.
The resistance row mean against $\pi$ at $x$ is
$L^+_{xx}-2(L^+\pi)_x+\sum_z\pi_zL^+_{zz}$, giving the first two
identities of \eqref{hit} in these units.

We record a consequence for both clocks. Pathwise they are nondecreasing
when targets are added. For either $D_A=C_A$ or $D_A=C_A^+$,
\begin{equation}\label{times}
             0\le\E_x(D_{A\cup S}-D_A)\le\Delta_x(S\mid A).
\end{equation}
For a singleton the added conditional mean on $\{C_A<H_y\}$ at
$v=V_A$ is $h(v,y)\le\rn(v,y)$ for the first clock. For the second
it is
\[
 h(v,y)+h(y,x)-h(v,x)
 =\tfrac12\big(\rn(v,y)+\rn(y,x)-\rn(v,x)\big)\le\rn(v,y).
\]
Now use \eqref{margid} and telescope.

\section{Local times on small sets and along a crossing}\label{localtimes}

Run the walk in continuous time, inserting independent mean-one
exponential holding times before dividing elapsed time by $n^2$. This
preserves the order of discoveries and the expected values of the two
clocks and hitting times, by conditioning on the jump chain. The same
notation will be used for the scaled clocks. Define
\[
 L_v(t)=n\int_0^t\one_{\{X_s=v\}}\,ds,\qquad
 \sigma_v(a)=\inf\{t:L_v(t)\ge a\}\quad(a>0).
\]
Thus $L_v$ is the original occupation time divided by $n$. We use
$\sigma_v(0)=0$ when starting at $v$. The next estimate uses chaining in
the resistance metric, as in the cover time bounds of
\cite{BDNP,DLP}. We need a bound for a selectable subcollection of cells.

\subsection{Packing and inverse local times}

\begin{lem}\label{packing}
There is an absolute $B$ such that for $0<r\le1$ any set of vertices
at pairwise $\rn$-distance at least $r$ has size at most $B/r$.
Also $\diam(V,\dn)\le3$. If $12d/n\le r\le1$, every closed $\dn$-ball
of radius $r/3$ contains at least $rn/12$ vertices.
\end{lem}
\begin{proof}
On a shortest path of $j$ steps, take vertices at steps $0,3,6,\ldots$.
Their closed one-neighborhoods are disjoint, so
$(\lfloor j/3\rfloor+1)(d+1)\le n$, proving the diameter bound.
Put $a=rn/(3d)\ge4$ for the ball assertion. If the ball is proper,
take a shortest path from its center to the outside. The same
neighborhoods at steps $0,3,\ldots$ up to $\lfloor a\rfloor-1$
lie in the ball. There are at least $\lfloor a\rfloor/3\ge a/4$
of them. This gives the claim, also immediate for a full ball.
Since $\rn\le\dn$, these balls about $r$-separated centers are disjoint.

For $r<12d/n$, centers with at least $d/2$ neighbors at $\rn$-distance
less than $r/3$ number at most $2n/d<24/r$, by disjointness. Each other
center contributes at least $dr/6$ to the sum of $\rn$ over oriented
edges. The total is $2(d/n)(n-1)$ by Foster's identity. Indeed
$L=\sum_{uv\in E}(e_u-e_v)(e_u-e_v)^T$, so the sum of $R_G$ over
unoriented edges is $\operatorname{tr}(LL^+)=n-1$. Hence there are
at most $12/r$ centers of the second kind. We can take $B=36$.
\end{proof}

\begin{lem}\label{inverse}
For distinct $v,w$ let $R=\rn(v,w)$. If $0\le u\le\sqrt t$ then
\begin{equation}\label{lt}
 \E_v\sigma_v(t)=t,\qquad
 \Prob_v\{L_w(\sigma_v(t))\le(\sqrt t-u)^2\}\le e^{-u^2/R}.
\end{equation}
\end{lem}
\begin{proof}
On the local clock at $v$ departures form a Poisson process of rate
$n$, with independent excursions as marks. The mean duration away in
original units is $n-1$, since the mean return step count is
$1/\mu_n(v)=n$ and the first holding time has mean one. Thus the mean
original time to level $t$ is $nt+nt(n-1)=n^2t$.

The probability an excursion reaches $w$ is $1/(dR_G(v,w))=1/(nR)$.
In fact the potential equal to one at $v$ and zero at $w$ is the
probability of hitting $v$ first. The sum over neighbors of $v$ of
one minus this potential is the unit-voltage current $1/R_G(v,w)$.
Divide by $d$ to obtain the probability. Interchanging the poles gives
the same value. After a successful hit of $w$, the number of holds at
$w$ before reaching $v$ is consequently geometric on the positive
integers with parameter $1/(nR)$. Each hold in local units is
exponential of rate $n$. The sum is exponential of mean $R$, by
summing the geometric series of Laplace transforms.

Thinning the departure process leaves rate $1/R$. The total local
time at $w$ therefore has transform
\[
 \E_v e^{-\lambda L_w(\sigma_v(t))}
 =\exp\left(\frac tR\left(\frac1{1+\lambda R}-1\right)\right)
 =\exp\left(-\frac{t\lambda}{1+\lambda R}\right).
\]
Exponential Markov inequality with $\lambda=u/(R(\sqrt t-u))$ gives
\eqref{lt}. For $u=\sqrt t>0$ let $\lambda\to\infty$, and for $t=0$
the assertion is immediate.
\end{proof}

\subsection{A partition with two simultaneous estimates}

A list of roots is an $a$-net of $W$ if every member of $W$ has
$\rn$-distance at most $a$ from some root. Repeated roots are allowed.

\begin{lem}\label{cells}
Suppose $0<r\le1$ and at most $B'/r$ roots $z_i$ in $W\subseteq V$
form a $3r$-net of $W$. There is a partition into cells $W_i$, possibly
empty, one for each index. The walk always runs on the full graph.
Write $b_i=\E_{z_i} C_{W_i}^+$.
There is a constant $A$ depending only on $B'$ such that for any set $I$
of $m\ge1$ indices,
\begin{equation}\label{small}
                 \sum_{i\in I} b_i\le A mr\log\frac A{mr}.
\end{equation}
For the same cells and every $0<\xi<1$ there are levels $t_i>0$ with
\begin{equation}\label{high}
 \sum_i t_i\le A(1+\log(1/\xi)),\qquad
 \Prob_{z_i}\{C_{W_i}>\sigma_{z_i}(t_i)\}\le\xi .
\end{equation}
\end{lem}
\begin{proof}
Take the given roots as level zero. At level $j\ge1$ choose a maximal
$r2^{-j}$-separated subset of $W$. It covers $W$ within that radius
and has size at most $B2^j/r$ by Lemma~\ref{packing}. Stop at the first
positive level $J_0$ which contains all of $W$. It exists by finiteness.
Give each node a nearest parent at the preceding level, breaking ties
once and for all. Each link has length at most $6r2^{-j}$, using $3r$
at the first level and $r2^{1-j}$ later. Assign the vertices at the last
level by their root ancestry. In particular the cells do not depend on
$\xi$. If a root repeats one may direct all its children to a single
occurrence.

Let $k_{ij}$ count the nodes at level $j$ descended from occurrence $i$.
For $1\le j\le J_0$ put
\[
 u_{ij}=\left(6r2^{-j}\log\frac{2^{j+1}(1+k_{ij})}{\xi}\right)^{1/2},
 \qquad
 t_i=\left(2\sum_{j=1}^{J_0}u_{ij}\right)^2,\qquad
 a_{ij}=\sqrt{t_i}-\sum_{l=1}^j u_{il}.
\]
Set $a_{i0}=\sqrt{t_i}$. The thresholds $a_{ij}$ are all positive.
Start at $z_i$. At the deadline $\sigma_{z_i}(t_i)$ require every
descendant at level $j$ to have square root local time at least $a_{ij}$.
If a requirement fails there is a failed child with a successful parent.
For a fixed such link, start observing at the parent's first hit. Stop
when the parent attains local time $a_{i,j-1}^2$. This level is
deterministic. On the event in question it is attained by the deadline.
Child occupation before the parent's first hit or after this stopping
time can only help the child. Thus failure on the link is contained in
the lower-tail event of Lemma~\ref{inverse} for this fresh walk with
$u=u_{ij}$. We have imposed no conditioning on the deadline.
Coincident nodes cannot fail the link. Otherwise the strong Markov
property bounds its failure probability by
$\xi/(2^{j+1}(1+k_{ij}))$. Summing over links gives at most $\xi$.
If all requirements hold, positive occupation at the last level
ensures coverage.

For the sums use Cauchy--Schwarz with weights $2^{-j/2}$. With $C_0$
an absolute constant, increasing it when needed, this gives
\[
 \begin{aligned}
 \sum_{i\in I}t_i
 &\le 4\left(\sum_{j\ge1}2^{-j/2}\right)
      \sum_{i\in I}\sum_{j=1}^{J_0}2^{j/2}u_{ij}^2\\
 &\le C_0 mr\sum_{j\ge1}2^{-j/2}
    \left(j+1+\log(1/\xi)+\log\left(1+\frac{B2^j}{mr}\right)\right).
 \end{aligned}
\]
Indeed concavity of the logarithm and $\sum_i k_{ij}\le B2^j/r$
give the last term. For $z=mr$ we can bound it by
$j\log 2+\log(1+B/z)$. The sum is therefore at most
$C_0 z(1+\log(1/\xi)+\log(1+B/z))$. As $z\le B'$, this proves the
sum bound in \eqref{high} for all indices.

Use the same partition with $\xi=1/2$. From $z_i$ run fresh trials
of length $t_i$ on its local clock until a single trial covers $W_i$.
They end at $z_i$ and each has mean elapsed time $t_i$ by
\eqref{lt}. Given the past, a new trial fails with probability at most
$1/2$. Trial $j$ is needed with probability at most $2^{1-j}$ and
its mean conditional on being needed is $t_i$. Hence $b_i\le2t_i$.
Increasing $A$ so that $A>eB'$ and using the preceding sum bound
at $\xi=1/2$ proves \eqref{small}.
\end{proof}

The cost of adjoining a cell when its root is already a target is at
most $2b_i$. This follows from \eqref{joint} with $B=\{z_i\}$ and
the second line of \eqref{F}. In particular the sum of all $b_i$ is
bounded by a constant depending only on $B'$.

\subsection{A nearly additive sequence of marks}

The next estimate is the finite-dimensional local time calculation
behind the first Ray--Knight theorem on an interval. We derive it here
to make the order of uniformity explicit.

\begin{lem}\label{cross}
Given $0<\beta<1/4$ and $\zeta>0$ there is $\gamma>0$ such that, for
each integer $q\ge2$, there is $\delta>0$ with the following property.
Suppose $s>0$ and $x_0,\ldots,x_q$ satisfy
\begin{equation}\label{almost}
 \left|\frac{\rn(x_i,x_j)}s-\frac{|i-j|}q\right|\le\delta
                  \qquad(0\le i,j\le q).
\end{equation}
Then, with $b=x_q$,
\[
 \Prob_{x_0}\left\{\min_{\beta\le i/q\le1-\beta}
                  L_{x_i}(H_b)<\gamma s\right\}<\zeta .
\]
The assertion holds in reverse order as well.
\end{lem}
\begin{proof}
Take $\delta<1/(2q)$ so that all marks are distinct. For $i,j<q$
let $G_{ij}=\E_{x_i} L_{x_j}(H_b)/s$. Delete the row and column of
$b$ from $L$ to obtain $L_b$. In original time the killed generator
is $-L_b/d$. Integrating its semigroup to infinity gives $d L_b^{-1}$,
the matrix of mean occupation times before hitting $b$. The $j$th
column of $L_b^{-1}$ is the unit-current potential from $j$ to $b$
with $b$ grounded, in the original network. Dividing occupation by
$ns$ gives
\begin{equation}\label{green}
 G_{ij}=\frac{\rn(x_i,b)+\rn(x_j,b)-\rn(x_i,x_j)}{2s}.
\end{equation}

For a nonnegative diagonal matrix $\Lambda$ put
$f_i=\E_{x_i}\exp(-\sum_{j<q}\Lambda_{jj} L_{x_j}(H_b)/s)$.
This is survival to $b$ with additional killing rates
$\Lambda_{jj}/(ns)$ at $x_j$ in original time. If $f$ is extended to
all vertices by the same expectation, $f(b)=1$ and on the other
vertices $L_b(\one-f)=d\,\operatorname{diag}(\text{killing rates})f$,
by first-step analysis. Multiply by $L_b^{-1}$ and restrict to the
marks to get $f=\one-G\Lambda f$. The matrix $M=I+G\Lambda$ is
invertible since $G$ is positive definite and $G\Lambda$ is similar
to a nonnegative symmetric matrix. The rank-one determinant identity
gives
\[
 f_0=1-G_{0,*}\Lambda M^{-1}\one
    =\frac{\det(I+(G-\one G_{0,*})\Lambda)}{\det(I+G\Lambda)}.
\]

For fixed $q$ as the error in \eqref{almost} tends to zero, the matrix
$G$ tends to $G^0_{ij}=\min(t_i,t_j)$ with $t_i=1-i/q$. If $i\le j$
this entry is $t_j=G^0_{0j}$. Thus $G^0-\one G^0_{0,*}$ is strictly
lower triangular and the numerator tends to one. The limiting transform
is that of
\[
          \left(\tfrac12(B_1(t_i)^2+B_2(t_i)^2)\right)_{0\le i<q}
\]
for independent standard Brownian motions. In fact each Gaussian
vector has covariance $G^0$ and Gaussian integration contributes
$\det(I+G^0\Lambda)^{-1/2}$. The continuity theorem for Laplace
transforms proves weak convergence on the fixed mesh.

Almost surely $Y(t)=(B_1(t)^2+B_2(t)^2)/2$ has a positive minimum on
$[\beta,1]$. To see this, at time $\beta$ the planar position is
nonzero almost surely. From radius $r_0$ in an annulus $a<r_0<R_0$,
the probability of hitting the inner circle before the outer is
$\log(R_0/r_0)/\log(R_0/a)$ by harmonicity of the logarithm and optional
stopping. Let $a\downarrow0$ and then $R_0\uparrow\infty$. The path
cannot hit zero on the indicated interval, and continuity gives the
claim. Choose $\gamma>0$ with
$\Prob\{\min_{[\beta,1]}Y\le\gamma\}<\zeta/2$. This choice is independent
of $q$. For each $q$, the event that the minimum over the indicated
coordinates is at most $\gamma$ is closed. If no $\delta$ worked, a
sequence of errors tending to zero would contradict the weak convergence
upper bound for this event. Reversal preserves \eqref{almost}.
\end{proof}

\section{Limits of the metric spaces}\label{compact}

We give the compactness details since the graph metric and the
resistance metric play different roles. We say finite measured metric
spaces converge to $(X,D,\mu)$ if there are maps $f_n$ into this
compact space whose distortion and covering radius tend to zero and
whose image probabilities converge weakly to $\mu$. Here distortion
means the supremum of the absolute errors in all pair distances.
For marked spaces we also require convergence of the images of the
marks. Every point of $X$ has representatives, meaning vertices with
images tending to that point.

Uniform diameter bounds and uniform bounds on the size of a net at
each fixed scale give such a subsequence. Here are details of the
construction. In each space successively extend a separated set to
maximal separated sets at radii $2^{-j}$, $j\ge1$, starting with a
specified point if needed. The cardinalities at a fixed level are
bounded, since each ball of radius $2^{-j-2}$ in a covering holds at
most one such point. Label in order of addition. By a diagonal
subsequence the cardinalities stabilize at every fixed level and all
distances between the labels converge. Identify zero distances and
complete the union of the limiting nets. Each level is still a net of
its radius for every later level and hence for the completion. This
gives compactness. Use a level tending to infinity sufficiently slowly
that its cardinality has stabilized and its entire distance matrix
has error tending to zero. Mapping each vertex to a nearest label
at that level gives the asserted maps by the triangle inequality.
Pass to a further subsequence for image probabilities and any finite
number of extra marks, using compactness.

Apply this first when $d=o(n)$, including the possibility $d=2$.
By Lemma~\ref{packing}, for each fixed $0<r\le1$, eventually the
$\dn$-packing numbers at scale $r$ are at most $12/r$. Thus we may
take a limit $(X,D,\mu)$ for $\dn$. We will use four properties.

\begin{enumerate}
\item The space is geodesic. On graph geodesics between representatives
of two given points, midpoints have distance error at most $d/n$.
Any limiting midpoint is exact. Repeated bisection gives an isometry
on dyadic subdivisions of the desired interval, by the triangle
inequality and the distance of the endpoints. Extend by completeness.
\item The one-dimensional Hausdorff measure $\HH$ for $D$, normalized
to give intervals their usual lengths, satisfies $\HH(X)\le C_1$ for
an absolute constant. Indeed for arbitrarily small $r$ the limiting
nets give covers by $O(1/r)$ sets of diameter at most $2r$.
Also $\mu$ has full support. For any open ball choose a smaller
concentric closed ball inside it. A $\dn$-ball of a sufficiently small
fixed radius about a representative has image in that closed ball
eventually and has probability bounded below by Lemma~\ref{packing}.
The closed-set inequality for weak convergence proves the assertion.
\item There is a continuous pseudometric $\rho\le D$ on $X$ such that
on a further subsequence
\begin{equation}\label{unif}
        \sup_{v,w\in V}|\rn(v,w)-\rho(f_n(v),f_n(w))|\longrightarrow0 .
\end{equation}
Take limits of $\rn$ between all the net labels. Each difference of
two distances is bounded by the sum of the two endpoint displacements
in $\dn$. Thus the limits extend uniquely to $X$, and approximation by
a fixed fine net followed by increasing its fineness proves uniformity.
Write $X_\rho$ for the compact metric quotient identifying points at
zero $\rho$-distance. It carries the image probability of $\mu$.
\item For $\rho$ as in \eqref{unif}, set $p(z)=\int\rho(z,w)\,d\mu(w)$.
Then $\sup_v|p_n(v)-p(f_n(v))|\to0$, and the mean pair distances
converge. Indeed the family $\rho(z,\cdot)$ is compact in the uniform
norm as $z$ ranges over $X$. Approximate it by a finite uniform net to
pass from weak convergence to convergence of all the integrals at
once. Integrate again for pairs.
\end{enumerate}

\subsection{A countable family of arcs}

Start at any root of $X$ and consider a countable dense list of
points. At each stage skip points already in the finite tree constructed
so far. Otherwise attach a geodesic from the new point to a nearest
point of that tree, which exists by compactness. A first intersection
before the chosen endpoint would contradict minimality. Splitting at
the attachment if necessary gives a finite tree of geodesic arcs.
Its intrinsic distances can be larger than $D$. As the arcs are disjoint
except for endpoints, their lengths sum to at most $\HH(X)$.

In fact their union exhausts $\HH$ up to a null set. Fix a finite stage
$T$. Group the later arcs into branches as follows. A new arc attaching
directly to $T$ starts its own branch. An arc attaching outside $T$
belongs to the branch containing its attachment. Each branch together
with its attachment on $T$ has diameter at most the sum of its arc
lengths, and this remains true of the closure. For a point $z\notin T$
put $a=D(z,T)>0$. A sequence of points of the dense union tending to
$z$ must eventually belong to branches of length at least $a/2$.
There are finitely many such branches. A subsequence in one branch
shows that its closure contains $z$. The closures therefore cover
$X\setminus T$, with sum of diameters and maximum diameter bounded
by the tail sum of the lengths. As $T$ increases this tail tends to
zero. Applying the definition of Hausdorff measure to the set missed
at \emph{every} stage proves the assertion.

There is also a $1$-Lipschitz surjection from $[0,2\HH(X)]$ onto $X$
starting at the root. Traverse every edge of a finite stage twice at
unit speed, returning to the root, and stay there for the unused time.
These maps are $1$-Lipschitz for $D$. By the Arzel\`a--Ascoli theorem
a subsequence converges uniformly. Every point in the dense list is
visited eventually at every stage. Taking a convergent subsequence
of its visiting times puts it in the limiting image, which is compact
and therefore all of $X$.

\section{From finitely many targets to all vertices}\label{transfersec}

\begin{prop}\label{transfer}
Suppose $d=o(n)$ and take a subsequence with the limits of
Section~\ref{compact}. For starts $x_n$ with $f_n(x_n)$ convergent and
every $\eps>0$, there are sets $A_n$ containing $x_n$, of bounded
cardinality as $n\to\infty$, such that
\begin{equation}\label{residual}
       F_{x_n}(V)-F_{x_n}(A_n)\le\eps
       \quad\text{for all sufficiently large }n.
\end{equation}
If every finite subset of $X$ has a closed tour of $\rho$-length at
most $2c$, then
\begin{equation}\label{full}
             \limsup_n\max_x F_x(V)\le c .
\end{equation}
\end{prop}
\begin{proof}
We first construct the sets without any tour hypothesis.

\paragraph{A curve for choosing the marks.}
Root the construction of Section~\ref{compact} at the limiting start.
Project its surjection onto $X_\rho$ and parametrize the projection by
accumulated length in $\rho$. In detail, if $\phi$ is the projected
curve, let $l(t)$ be its variation on $[0,t]$, the supremum of chord
sums over partitions. Variation is additive on adjacent intervals by
inserting their common endpoint and taking suprema. Thus $l$ is
nondecreasing and $1$-Lipschitz, and
$\rho(\phi(t),\phi(t'))\le |l(t)-l(t')|$. Consequently $\phi(t)=w(l(t))$
defines a $1$-Lipschitz surjection $w:[0,L]\to X_\rho$, with
$L\le2\HH(X)$. On any subinterval its variation equals the length
of that subinterval, since partitions before the change of parameter
map to partitions with the same chord sums.

If $L=0$ the diameter for $\rn$ tends to zero. At every fixed $r>0$
the start alone eventually forms a $3r$-net. Lemma~\ref{cells} and
\eqref{joint} give cost at most $2Ar\log(A/r)$ beyond the start.
Take $r$ small. Henceforth $L>0$.

\paragraph{Blocks and their mesh.}
Choose $0<\beta,\zeta<1/4$ and then $\gamma$ from Lemma~\ref{cross}.
Take an integer $q\ge2$ and the corresponding $\delta$ in that lemma.
Divide $[0,L]$ into $k$ blocks of length $s=L/k$. A block is good
if its chord length is at least $(1-\delta/2)s$. With $\delta$ fixed,
the number $N_k$ of other blocks satisfies $sN_k\to0$. Indeed for
any $a>0$ take a fixed partition with chord sum at least $L-a$.
Inserting its interior points in the regular subdivision increases the
sum by at most $2s$ per inserted point. The refinement has chord sum
at least $L-a$. Thus the chord deficit of the subdivision tends to
zero, whereas each bad block contributes more than $\delta s/2$.
For $t\le t'$ in a good block $[v,v+s]$, the triangle inequality gives
\[
 (1-\delta/2)s
 \le (t-v)+\rho(w(t),w(t'))+(v+s-t').
\]
Hence the chord of any subinterval differs from its length by at most
$\delta s/2$.

Use the $kq+1$ mesh points at spacing $r=s/q$, including both ends.
Choose representatives of their images first in $X$ and then in the
graphs, taking $x_n$ at time zero. Denote their set by $A_n$, keeping
the list of occurrences for the partition. At fixed $k,q$ the
distances between the representatives differ from the corresponding
chords by $o_n(1)$ by \eqref{unif}. In particular \eqref{almost} holds
on each good block for large $n$. For any graph vertex the projection
of its image lies on the curve and is within $r$ of some mesh image.
The finite number of representatives and \eqref{unif} therefore give a
$3r$-net eventually. Take $k$ large enough for $r\le1$. Since
$1+L/r\le(1+2C_1)/r$, Lemma~\ref{cells} applies with an absolute $B'$.
Use its partition of $V$ and choose the levels with $\xi=\zeta/q$.

\paragraph{Cells treated individually.}
Set aside an occurrence if it belongs to a bad block, if its parameter
is within $\beta s$ of either end of its block, or if $t_i>\gamma s$.
A shared block endpoint is set aside just once. If $m$ occurrences
are set aside, the three counts give
\[
 \begin{aligned}
 m&\le(q+1)N_k+2k(\beta q+1)
                  +\frac{A(1+\log(q/\zeta))}{\gamma s},\\
 mr&\le(1+1/q)sN_k+2L(\beta+1/q)
                  +\frac{A(1+\log(q/\zeta))}{\gamma q}.
 \end{aligned}
\]
The last count follows by summing the large levels in \eqref{high}.
All roots are targets already. Thus these cells together cost at
most $2Amr\log(A/(mr))$ by \eqref{small} and \eqref{joint}, interpreted
as zero for $m=0$.

\paragraph{A crossing of one good block.}
Let $I$ index the remaining occurrences in this block and write
$S=\bigcup_{i\in I}W_i$. Let $a,b$ be its endpoint representatives.
For a walk from $a$, let $S_0$ be the part of $S$ still unvisited at
$H_b$. Lemma~\ref{cross} shows that the probability some root in $I$
has local time below $\gamma s$ by $H_b$ is less than $\zeta$.
For each $i\in I$ the event
\[
    \{L_{z_i}(H_b)\ge t_i,\ C_{W_i}>H_b\}
\]
requires that after the first hit of $z_i$ the fresh walk has failed to
cover $W_i$ by the time it accumulates $t_i$ at $z_i$. Indeed there
was no earlier occupation at $z_i$, and earlier visits to members of
$W_i$ only help. By the strong Markov property and \eqref{high} its
probability is at most $\zeta/q$. This bounds a joint event without
conditioning on the amount of local time at $H_b$. As $t_i\le\gamma s$
and $|I|\le q-1$, the union bound gives
\begin{equation}\label{miss}
                         \Prob_a(S_0\ne\varnothing)\le2\zeta .
\end{equation}
The same proof works from $b$ to $a$.

\paragraph{The expected cost after the crossing.}
For $B=\{a,b\}$ the cover from $a$ of $B$ finishes at $H_b$. Condition
on the entire history up to $H_b$. In the first line of \eqref{F} the
common prefix has cost $2H_b-p_n(b)+p_n(a)$. The targets that remain
for the larger set are precisely $S_0$. Thus we have the identity
and bound
\begin{equation}\label{aftercross}
 \Delta_a(S\mid B)=\E_a[F_b(S_0)]
       \le\Prob_a(S_0\ne\varnothing) F_b(S).
\end{equation}
Here $F_b$ is a deterministic function of a set, evaluated at the
random set $S_0$. Its monotonicity and its value zero on the empty
set justify the inequality.

To bound $F_b(S)$ enlarge $S$ by all marks in the block. Insert them
in reverse order from $b$, using twice the preceding mark as the two
anchors in \eqref{ins}. Their cost is at most the chord sum
$s+o_n(1)$. Adjoining the cells of $I$ now costs at most
$2\sum_{i\in I}b_i$. This bound also holds for $F_a(S)$ using forward
order. When adding $S$ to the targets of the full walk, both endpoints
are already targets. By \eqref{joint}, \eqref{miss} and \eqref{aftercross}
the increment is at most
\[
           2\zeta\left(s+o_n(1)+2\sum_{i\in I}b_i\right).
\]
Summing over good blocks uses $ks=L$ and disjoint index sets $I$.
To make the uniformity explicit, take $B'=1+2C_1$. The number of
cells times $r$ is $L+r\le B'$. Since $A>eB'$, the function
$z\mapsto Az\log(A/z)$ increases on $(0,B']$. Thus \eqref{small}
gives $\sum_i b_i\le AB'\log(A/B')$. Using $L\le2C_1$, the total
increment is at most
\[
         C_2\zeta+o_n(1),\qquad C_2=4C_1+4AB'\log(A/B').
\]
The constant $C_2$ is absolute. Only the $o_n(1)$ term depends on
$k$ and $q$, which are held fixed as $n\to\infty$.

\paragraph{Order of choices.}
Choose $z_0>0$ small enough that $2Az\log(A/z)<\eps/3$ on
$0<z\le z_0$. Take $\beta,\zeta$ small enough that $2L\beta<z_0/4$
and $C_2\zeta<\eps/3$. With $\gamma$ now fixed, take $q$ so large
that the two terms involving $1/q$ after $2L\beta$ in the bound for
$mr$ sum to less than $z_0/2$. Fix $\delta$ for this $q$. Then take
$k$ sufficiently large that $(1+1/q)sN_k<z_0/4$. Finally let $n$
increase with the entire mesh fixed. All the remaining errors total
less than $\eps/3$ eventually. This proves \eqref{residual}.

To prove \eqref{full} take starts maximizing $F_x(V)$ on a subsequence
realizing the limsup, and pass to convergent images. For the fixed mesh
the tour hypothesis gives a closed order of length at most $2c$
through its finitely many representatives in $X$, including the
limiting start. Repetitions can be inserted next to their first
occurrence at zero cost in the limit. Transferring this order gives
length at most $2c+o_n(1)$ on the graphs. Corollary~\ref{tour} and
\eqref{residual} give the result as $\eps\downarrow0$. The length $L$
of the curve used to locate the targets need not equal the bound on
the length of their tour.
\end{proof}

\section{Balls with two boundary points}\label{tubesec}

We continue with $d=o(n)$ and $d\ge3$. The decomposition in this
section uses only $(X,D,\mu)$, before taking the metric quotient.

\begin{lem}\label{tubes}
Given $\eta>0$ and a finite set $P\subset X$, there are finitely many
open $D$-balls $U_i$ whose closures are pairwise disjoint and miss $P$.
Each closure has diameter at most $\eta$ and $0<m_i=\mu(U_i)\le\eta$.
The sphere of each ball consists of two points $a_i,b_i$ of zero mass,
lying on a geodesic through its center which extends past both points.
Moreover
\[
              Z=X\setminus\bigcup_i U_i
\]
has $\HH(Z)<\eta$ and finitely many connected components.
\end{lem}
\begin{proof}
We first analyze where other parts of the space can approach a geodesic
arc $J$. Write $j:[0,l]\to J$ for an isometry. We claim that for
Lebesgue almost every $u\in(0,l)$, with $z=j(u)$,
\begin{equation}\label{density}
                  \HH(B_D(z,t)\setminus J)=o(t)\qquad(t\downarrow0).
\end{equation}
For $k\ge1$, restrict $\HH$ to $\{v:0<D(v,J)<1/k\}$ and push it to
the real line by $v\mapsto D(j(0),v)$. The resulting finite measures
$\nu_k$ decrease and their total masses tend to zero by continuity from
above. The one-dimensional differentiation theorem for finite measures
gives, at almost every $u$ simultaneously for all $k$,
\[
           \lim_{t\downarrow0}\frac{\nu_k([u-t,u+t])}{2t}=g_k(u),
\]
where $g_k$ is the density of the absolutely continuous part. These
limits decrease in $k$ and $\int g_k\le\nu_k(\R)\to0$, so $g_k(u)$
decreases to zero almost everywhere. For $t<1/k$ all the points counted
on the left of \eqref{density} belong to the restriction and project
into $[u-t,u+t]$. Dividing by $t$ and taking the limsup gives at most
$2g_k(u)$ for every $k$. This proves \eqref{density}, including the
case of singular projected mass.

Fix such a $z$, away from $P$, the endpoints of $J$ and the atoms of
$\mu$. For small $t$, the radii in $(t,2t)$ whose spheres meet
$X\setminus J$ form a set of length $o(t)$. Indeed these radii lie in
the image of $B_D(z,2t)\setminus J$ by the $1$-Lipschitz distance to
$z$, so their outer length is bounded by \eqref{density}. They are
measurable, since $X\setminus J$ is a countable union of compact sets
and so is its distance image. Exclude also the countably many radii
meeting atoms of $\mu$. For all remaining small radii $a$ the sphere
is exactly $\{j(u-a),j(u+a)\}$. The arc extends past both points, so
they are genuine boundary points. In a geodesic space the closed ball
is the closure of the open ball, by following geodesics from the center.
As $\mu(\{z\})=0$ and $P$ is finite, we can require at the same time
that the closed ball miss $P$, have mass at most $\eta$ and have
diameter at most $\eta$. Its open ball has positive mass by full support.
The admissible radii have positive measure in every sufficiently small
$(t,2t)$. We take them at Lebesgue density points of that set and in
the set itself. In particular each may be decreased by an arbitrarily
small positive amount to another admissible radius.

Choose a finite tree from Section~\ref{compact} missing less than
$\eta/4$ of the length. Split at its finitely many attachments and
trim the ends of the resulting arcs, losing less than $\eta/4$ in
total. The remaining compact subintervals are disjoint. If there is
more than one, their mutual distances have a positive minimum.
Restrict radii to less than a third of this minimum and to less than
the distance along the interval to its ends. On each interval the
closed intervals $[u-a,u+a]$ from the preceding construction form a
Vitali cover of a full-measure subset of its interior. The only
exceptions needed are those in \eqref{density}, the finite marked set
and countably many atoms. By the interval Vitali covering theorem
select a disjoint family covering up to a null set, then finitely many
members missing less than $\eta/4$ in total over all the intervals.
Even if endpoints touch, shrink the finitely many radii as above,
losing less than another $\eta/4$ in length. Center distances along
each geodesic equal parameter distances, now strictly greater than
the sums of the corresponding radii. Hence the full closed metric
balls are disjoint, including across distinct trimmed intervals.
Their open parts miss length less than $\eta$, since endpoints have
zero length.

If any ball was selected, follow a geodesic from a point of $Z$ to a
ball center up to the infimum of the times of entry into the union of
the open balls. The initial closed segment stays in $Z$, and its last
point is on a sphere because the union is finite. This includes the
case of entry time zero. Every component of $Z$ therefore contains
one of finitely many boundary points. With no balls, $Z=X$ is
connected.
\end{proof}

Form a finite multigraph $M$ on the components of $Z$, writing $[z]$
for the component of $z$. Each ball gives one edge between $[a_i]$
and $[b_i]$, with parallel edges and loops allowed. This graph is
connected. In fact every closed ball is connected by geodesics to its
center, and it meets $Z$ exactly in its two boundary points. A
partition of the components with no joining edge would give two
disjoint nonempty compact sets covering $X$, by adjoining the relevant
closed balls on each side. We allow the one-vertex graph with no edges.

\section{Electrical comparison with the finite network}\label{networksec}

Pass to a subsequence with degree fixed or tending to infinity and
write $c=\lim c_d$. Two finite results, proved in Appendix~\ref{cuts},
will be used on completions of the balls. All resistances in these
two results are for unit resistors and $m$ denotes the order.
\begin{itemize}
\item[(M)] A connected simple graph of minimum degree at least $d\ge3$
has resistance diameter at most $(m-1)/(d-1)$.
\item[(E)] A connected simple $d$-regular graph with $d\ge4$ even
has resistance diameter at most $(m-1)/d$.
\end{itemize}
The order of a completion can have either parity, even when the
original order is odd. This is why we need (E) at both orders.

\begin{prop}\label{network}
For fixed even degree there exists a set $J$ of edges of $M$ forming
an even subgraph, meaning that every vertex has even degree in $J$.
Assign resistances
\[
       \ell_i=m_i\quad(i\notin J),\qquad
       \ell_i=\frac d{d-1}m_i\quad(i\in J).
\]
In every other case put $J=\varnothing$ and $\ell_i=c m_i$ throughout.
With these choices,
\begin{align}
  \rho(a_i,b_i)&\le\ell_i, \label{local}\\
  \rho(x,y)&\le R_M([x],[y])+2\eta\qquad(x,y\in Z),\label{global}
\end{align}
where $R_M$ is effective resistance with edge resistances $\ell_i$.
\end{prop}

\begin{proof}
We work with fixed $\eta,P$ and the finitely many balls already
chosen. All limits in this proof are with this choice fixed.

\paragraph{Approximating the cuts.}
Write $z_i,r_i$ for the center and radius of $U_i$, take representatives
$z_{i,n}$ and let $U_{i,n}$ be open $\dn$-balls about them with radii
$r_{i,n}\to r_i$. They are connected since shortest paths to the center
stay in the ball. We have
\begin{equation}\label{mass}
                         |U_{i,n}|/n\longrightarrow m_i .
\end{equation}
For any $a>0$ small, the preimage of the open ball of radius $r_i-a$
is eventually contained in $U_{i,n}$, which is contained in the
preimage of the closed ball of radius $r_i+a$. Apply weak convergence
to these two sets and let $a\downarrow0$, using the zero mass of the
sphere. By compactness any limit of images of vertices in $U_{i,n}$
is in $\overline U_i$. Thus distinct graph balls are eventually
disjoint with no edge between them, since $d/n\to0$.

For fixed even $d$ choose $r_{i,n}$ in a window of width $n^{-1/2}$
about $r_i$ so the number of leaving edges is $O_d(\sqrt n)$. In fact
the edge $vw$ participates for a set of radii of length at most
$|\dn(z_{i,n},v)-\dn(z_{i,n},w)|\le d/n$. Summing over $nd/2$ edges
bounds the integral of the cut size by $d^2/2$. A radius with cut
size at most the window average suffices.

\paragraph{Identifying the sides.}
For each leaving edge the images of both ends are within $o(1)$ of
the same member of $\{a_i,b_i\}$, uniformly over the cut. Otherwise a
subsequence would give a limit point on the sphere different from
those two, since the edge lengths tend to zero and its endpoints
straddle the radius. Label the edge by that member. The two sets of
inside ends are disjoint for large $n$ because $D(a_i,b_i)>0$.

Both labels occur. Consider the geodesic through $a_i$ and the center.
Take points on it at distances $r_i-h$ and $r_i+h$ from the center
on the $a_i$ side, with $h>0$ smaller than the available extension,
$r_i$ and $D(a_i,b_i)/8$. Their representatives lie inside and outside
respectively for large $n$. Join them by a graph shortest path of
scaled length $2h+o(1)$. Every image along this path is within
$3h+o(1)$ of $a_i$. Thus a leaving edge on it has label $a_i$.
The other side is obtained by the same construction through $b_i$.

The images of all vertices outside the graph balls have distance
$o(1)$ from $Z$ uniformly. Otherwise a limiting image would be inside
one of the open balls, contradicting the radius convergence. Label
each outside vertex by a nearest component of $Z$. These finitely many
compact components are positively separated when there is more than
one. It follows that adjacent outside vertices have the same label,
and the outside endpoint at side $a_i$ or $b_i$ has label $[a_i]$ or
$[b_i]$, respectively.

\paragraph{Parity at a ball and at a component.}
Suppose $d$ is fixed and even. Write $A_{i,n},B_{i,n}$ for the
numbers of edges leaving the two sides, counting every missing
incidence separately. Then
\[
 A_{i,n}+B_{i,n}
    =d|U_{i,n}|-2|E(G[U_{i,n}])|\equiv0\pmod2.
\]
The two numbers have the same parity. Pass to a subsequence on which
all these parities are fixed, and put $i\in J$ precisely when both
numbers are odd. For a vertex $W$ of $M$ let $O_W$ consist of all
outside vertices with label $W$. There are no edges to another
outside label. Hence
\[
 \sum_{i:[a_i]=W}A_{i,n}+\sum_{i:[b_i]=W}B_{i,n}
           =d|O_W|-2|E(G[O_W])|\equiv0\pmod2.
\]
Modulo two the left side counts the ends of $J$ at $W$. A loop
appears in both sums. This proves evenness without requiring $O_W$
to induce a connected subgraph.

\paragraph{An energy inequality inside each ball.}
Suppose $g$ has values $A,B$ on the inside ends on the two respective
sides, constant within each side. We claim
\begin{equation}\label{inside}
 \frac nd\sum_{vw\in E(G[U_{i,n}])}(g(v)-g(w))^2
          \ \ge\ \frac{(A-B)^2}{\ell_i+o(1)} .
\end{equation}
The error in the denominator is independent of $g$.

For the cases using (M), including $i\in J$, take two fresh disjoint
cliques of size $d+1$, one on each side. Join each inside vertex
missing at least one incidence to \emph{every} vertex of the clique on
its side, once per pair of vertices. The new graph is simple, connected
and of minimum degree at least $d$. Extend $g$ by the appropriate
constant to each clique. Every new edge has zero drop. Choose one
inside terminal on each side. By (M) their resistance in the completed
network, scaled by $d/n$ using the original $n$, is at most
\[
       \frac dn\,\frac{|U_{i,n}|+2(d+1)-1}{d-1}
             = m_i\lim_n\frac d{d-1}+o(1)=\ell_i+o(1).
\]
Here $d=o(n)$, and $\lim d/(d-1)=c$ for fixed odd or divergent
degree. For fixed even degree this calculation applies on $J$.
Apply \eqref{dir} to the extension.

For fixed even $d$ and $i\notin J$, pair the missing incidences on each
side separately. For each pair use a fresh $K_{d+1}$ with one edge
removed. Attach its two deficient vertices by one edge each to the
vertices of the pair. If both incidences belong to the same old
vertex, its two new neighbors are distinct. Different pairs have
disjoint new vertices. Thus no loop or parallel edge is introduced.
The old vertices recover exactly the degrees they lost. Both deficient
vertices now have degree $d$ and all other new vertices already had
that degree. Each added graph is connected and attached, and there
are at most $(d+1)O_d(\sqrt n)=o(n)$ new vertices in all. Extending
by the constant on the corresponding side costs zero energy. By (E)
the scaled resistance between the chosen terminals is at most
\[
              \frac dn\,\frac{|U_{i,n}|+o(n)}d=m_i+o(1).
\]
This gives \eqref{inside} in the remaining case.

\paragraph{Making the voltages constant.}
For a finite union $I$ of closed intervals in $\R$, put
\[
                 \psi_I(t)=\int_0^t\one_{\R\setminus I}(u)\,du .
\]
This nondecreasing contraction is constant on each interval, changes
any value by at most $|I|$ and reduces any difference in absolute value
by at most $|I|$. Composition with it cannot increase energy.

For \eqref{local} use as poles one inside end from each side. They
represent $a_i,b_i$. In the full graph take the scaled unit-current
potential $v_n$ between them. Its drop and energy are both the scaled
resistance $R_n$ between the poles. Since $v_n$ is $1$-Lipschitz for
$\rn$, the range of values on each group of inside ends is contained
in an interval of length $o(1)$ by \eqref{unif}. Collapse both intervals
by $\psi_I$, taking their union for $I$. The new function satisfies
\eqref{inside} with $|A-B|\ge(R_n-o(1))_+$, where $r_+=\max(r,0)$.
Its energy on the ball is at most $R_n$. Letting $R_n\to R=\rho(a_i,b_i)$
gives $R^2\le R\ell_i$, proving \eqref{local} also for $R=0$.

For \eqref{global}, take representatives of $x,y\in Z$ and the
unit-current potential $v_n$ from the first to the second, grounded at
the second. Equal poles may be handled with the zero function. Write
$R_n$ for their resistance in scaled units. Uniformly along $f_n$ the
potential converges to
\[
           v(z)=\tfrac12\big(\rho(x,y)+\rho(y,z)-\rho(x,z)\big)
\]
by the voltage formula and \eqref{unif}. Each component $W$ of $Z$
has image a compact interval $v(W)$ of length at most $\HH(W)$ since
$v$ is $1$-Lipschitz for $D$. Their lengths sum to less than $\eta$.
Enlarge each by $o(1)$ at both ends to contain the voltages of all
outside vertices with its label, of all inside ends on the corresponding
sides and of any terminal representing a point of $W$. Such an
enlargement exists by uniform convergence and the preceding label
estimates. The terminals can lie inside graph balls. The number of
intervals is fixed, so their union $I_n$ has length at most $\eta+o(1)$.

The values of $\psi_{I_n}$ on these intervals give a function $h_n$
on $M$. Its drop between $[x]$ and $[y]$ is at least
$(R_n-\eta-o(1))_+$. Apply \eqref{inside} to $\psi_{I_n}\circ v_n$
and sum over the disjoint balls. With
$\Delta_i h_n=h_n([a_i])-h_n([b_i])$ this gives
\[
      \sum_i\frac{(\Delta_i h_n)^2}{\ell_i}
                      \le\En(v_n)+o(1)=R_n+o(1).
\]
Indeed the finitely many denominators have positive limits and all
values are bounded. The Dirichlet inequality on $M$ now gives, for
$R=\rho(x,y)$,
\[
                 (R-\eta)_+^2\le R\,R_M([x],[y]).
\]
For $R>\eta$ divide by $R$ and discard the positive term $\eta^2/R$.
For $R\le\eta$ the conclusion holds directly. This proves
\eqref{global} even for coinciding labels.
\end{proof}

\section{Three bounds from the network}\label{consequences}

We use only \eqref{local}, \eqref{global}, evenness of $J$ and the
relations below for a common $\theta$.
\begin{equation}\label{rates}
 \ell_i=c m_i\quad (i\notin J),\qquad
 \ell_i=\theta c m_i\quad (i\in J),\qquad 1\le\theta\le2 .
\end{equation}
If $J$ is empty, put $\theta=1$. These hypotheses also allow
the degree refinement in Appendix~\ref{degree}.

\subsection{Closed tours}

Take a finite nonempty marked set $P\subset X$. Apply Lemma~\ref{tubes}
avoiding $P$ and double all edges of $M$ outside $J$. The resulting
connected multigraph has even degrees and hence an Euler circuit.
Its length is
\[
           2\sum_{i\notin J}\ell_i+\sum_{i\in J}\ell_i
                    \le2c\sum_i m_i\le2c .
\]
Record the points of $P$ at the first occurrence of their respective
labels, consecutively for a shared label. The one-vertex case permits
a stationary circuit. The resistance between two recorded labels is
at most the length of the intervening walk, by deleting cycles and
using a path as a unit flow. Apply \eqref{global} only between the
successive recorded points, including the closing pair. This gives
a $\rho$-tour of length at most $2c+2|P|\eta$, with an error independent
of the number of balls. As there are finitely many cyclic orders of
$P$, the minimum length is at most $2c$ on letting $\eta\downarrow0$.
Proposition~\ref{transfer} gives \eqref{full}.

\subsection{The range of a Lipschitz function}

\begin{lem}\label{dom}
If $w:X\to\R$ is $1$-Lipschitz for $\rho$, the distribution of $w$
under $\mu$ dominates Lebesgue measure divided by $c$ on the interval
$[\min w,\max w]$.
\end{lem}
\begin{proof}
Translate the minimum to zero, let the maximum be $R$, and include
both extreme points among the marks. Collapse the union $I$ of the
intervals $w(W)$ for components $W$ of $Z$ using $\psi_I$ from the
proof of Proposition~\ref{network}. Their total length is at most
$\HH(Z)<\eta$. The new function $\widetilde w$ gives values on $M$
with minimum zero and maximum $R'\ge(R-\eta)_+$. It is still
$1$-Lipschitz for $\rho$, so the difference in absolute value on
edge $i$ is $\Delta_i\le\ell_i$ by \eqref{local}.

Keep the mass of each component at its new value. Replace the values
on each ball by linear interpolation of its two boundary values with
mass $m_i$ uniform in the interpolation parameter. For a flat edge
this means a point mass. In a coupling with the original value, every
sample changes by at most $2\eta$. Indeed collapsing costs at most
$\eta$ and all the new values in a closed ball, including interpolations,
lie in an interval of length at most $\eta$.

For a level in $(0,R')$ avoiding the finitely many vertex values,
connectivity gives a crossing edge. Each crossing edge contributes
density $m_i/\Delta_i$ there. An edge outside $J$ contributes at least
$1/c$. If all crossings are in $J$, the cut has an even positive
number of crossing edges, since the sum of the degrees in $J$ on one
side counts internal edges twice. Each contributes at least $1/(2c)$.
This proves domination on $[0,R']$ for the interpolated law. Integrate
against any continuous nonnegative function on $[0,R]$ and let
$\eta\downarrow0$, using the coupling and $R'\to R$. This proves
domination as measures.
\end{proof}

In particular $\rho(x,y)\le c$, by taking $w=\rho(x,\cdot)$. Fix
$x,y$, let $R=\rho(x,y)$ and put
\begin{equation}\label{u}
              u_y(z)=\tfrac12(R+\rho(x,z)-\rho(y,z)).
\end{equation}
This $1$-Lipschitz function for $\rho$ takes values in $[0,R]$ and
sends $x,y$ to $0,R$. Thus
$\int u_y\,d\mu\ge R^2/(2c)$. Since twice this integral is
$R+p(x)-p(y)$, we obtain
\begin{align}
 p(y)-p(x)&\le R-R^2/c
            =c/4-(R-c/2)^2/c,\label{asym}\\
 \tfrac12\big(R+p(y)-p(x)\big)&\le R-R^2/(2c)
            =c/2-(R-c)^2/(2c).\label{directed}
\end{align}
The left side of \eqref{directed} is the limiting directed hitting mean
by \eqref{hit}. Notice that the two upper bounds are maximized at
different resistances.

\subsection{Mean pair resistance}

The bound for $K$ requires the average over all pairs. We first record
a fact about a finite tree with positive edge lengths, viewed as a
union of intervals with its path metric. Length measure on it is
denoted by $\lambda_T$. For the estimate below in integral form, see
\cite[Section~2, (5)]{VVp}. The branch move in the proof also appears
for trees with vertex weights in \cite[Section~4]{VVg}.

\begin{lem}\label{tree}
If a probability $\nu$ on such a tree dominates $\lambda_T/c$, then
two independent samples have mean distance at most $c/3$.
\end{lem}
\begin{proof}
At a vertex $v$ of degree at least three, detach one incident branch,
leaving any mass at $v$ in place. On the remaining tree put
$g(u)=\int d_T(u,z)\,d\nu_{\rm rem}(z)$, using the remaining mass
without renormalizing. Along a path between two leaves through $v$,
distance to any fixed $z$ is a constant plus distance along the path
to the point where the route from $z$ meets it. This is convex in
arclength. Thus $g$ is convex on the path, and one of the leaves
$u$ satisfies $g(u)\ge g(v)$. Attach the branch there with its lengths
and masses unchanged. Only pairs with one point in the branch and
the other outside change distance. The change of the mean is twice
the detached mass times $g(u)-g(v)$, hence nonnegative. Domination of
length is preserved. The old vertex retains degree at least two and
the chosen leaf ceases to be a leaf. This reduces the number of leaves
by one. This part of the argument works for arbitrary finite measures.

After finitely many moves the tree is an interval, unless it was a
point. Write $Q$ for its increasing quantile function. For
$0<s<t<1$ with $Q(s)<Q(t)$ the open interval between these quantiles
has mass at most $t-s$, since the distribution function at $Q(s)$ is
at least $s$ and its left limit at $Q(t)$ is at most $t$. It has mass
at least $(Q(t)-Q(s))/c$. Hence $Q$ is $c$-Lipschitz. For independent
uniform $U,V$ on $[0,1]$, $\E|U-V|=2\int_0^1\int_0^v(v-u)\,du\,dv=1/3$.
Applying $Q$ gives the result.
\end{proof}

We will show that
\begin{equation}\label{K}
                  \iint\rho(z,w)\,d\mu(z)d\mu(w)\le c/3 .
\end{equation}
The network can contain cycles with the larger resistance per unit
mass in \eqref{rates}. We open those cycles at random points. The
location of the mass at a cut edge requires a separate estimate.

\paragraph{Projecting the mass.}
Map each $z\in Z$ to $[z]$, and each $U_i$ to the label of one
chosen boundary point. Let $\nu$ be the resulting measure on $M$.
Remember the contributions $m_i$ separately, even at a common label.
For independent samples $z,w$ write $\widehat z,\widehat w$ for their
projections. Each move from a ball to its chosen boundary point costs
at most $\eta$ in $\rho$. Thus by \eqref{global} we have pointwise
\begin{equation}\label{proj}
           \rho(z,w)\le R_M(\widehat z,\widehat w)+4\eta .
\end{equation}

\paragraph{Splitting the even subgraph.}
Temporarily contract each component of $J$, including isolated vertices
as singleton components. Choose a spanning tree of the quotient.
Keep the corresponding edges outside $J$ at their original endpoints
and discard the other edges outside $J$. For each component with edges
of $J$ take an Euler circuit of length $L$ and realize its successive
edges on a circle of circumference $L$. This splits a repeated vertex
into its occurrences. Choose one occurrence of each vertex for all
attachments of retained edges outside $J$. An isolated vertex stays
as a point. The resulting circles and points are connected by the
retained edges in a tree pattern.

Lift the projected masses to this space as follows. For each retained
edge, lift $m_i$ to the occurrence of its chosen end on that very edge.
For a loop choose the incidence corresponding to the chosen boundary
point. For a retained edge outside $J$ use its attachment. For residual
masses from $Z$ and masses from discarded edges use the chosen
occurrence of the projected vertex. The resulting probability $\nu'$
projects back to $\nu$. This description specifies a lift for each
original sample, even if several masses with one label use different
occurrences.

Identifying the occurrences and restoring the discarded edges can
only decrease resistance. Thus the resistance between two lifts bounds
$R_M(\widehat z,\widehat w)$ from above. It is the sum $A+B$ of the
lengths $A$ of the connecting edges on their route and a contribution
$B$ from circles. Indeed the connecting edges are bridges and any
subnetwork attached at just one point carries no through current. On
each circle along the route the entry and exit points are determined
by the lifts and attachments. For separation $t$ along one arc the
parallel paths contribute
\[
                         t(L-t)/L .
\]
The formula also covers identical entry and exit points.

\paragraph{Cutting and rescaling.}
Independently cut each circle at a uniform point of its arclength,
and multiply all its lengths by $1/\theta$. We obtain a metric tree.
A cut almost surely avoids all vertices. For a fixed pair on the
circle, before rescaling the resulting distance is $L-t$ with
probability $t/L$ and $t$ otherwise. Its mean is $2t(L-t)/L$. Thus
if $D_0$ is the tree distance between the lifts before moving mass,
\begin{equation}\label{cutmean}
      D_0\ge A,\qquad
      \E[D_0\mid z,w]=A+(2/\theta)B\ge A+B
                         \ge R_M(\widehat z,\widehat w).
\end{equation}
Here the expectation averages over cuts. The common factor on each
circle is essential to this calculation.

\paragraph{Spreading along the tree.}
Each retained edge now has length $c m_i$, counting both pieces if
the edge contains a cut. Spread its assigned mass $m_i$ uniformly over
that length and leave all other mass where it was. The resulting
probability dominates tree length divided by $c$. To couple samples,
given the cuts move each sample of the assigned mass independently
to a uniform point of the appropriate edge or pair of pieces. Call
their new distance $D_1$.

On any uncut edge a sample moves by at most $\max_i\ell_i\le2c\eta$.
On a circle of original length $L$ the cut lies on edge $i$ with
probability $\ell_i/L$. Then the sample assigned to that edge may
have to go around the rest of the opened circle, but moves by at most
$L$. Summed over all circles the extra expected displacement of one
sample is bounded by
\[
           \sum_{i\in J}m_i\frac{\ell_i}{L(i)} L(i)
                  =\sum_{i\in J}m_i\ell_i\le 2c\eta ,
\]
where $L(i)$ is the length of its original circle. In particular
$\E|D_1-D_0|\le8c\eta$ by the triangle inequality. Conditional on
the cuts the two spread samples are independent with the same
probability, so Lemma~\ref{tree} gives $\E D_1\le c/3$. Combining
\eqref{proj} and \eqref{cutmean} yields
\[
             \E\rho(z,w)\le \E D_0+4\eta\le c/3+(4+8c)\eta .
\]
Let $\eta\downarrow0$ to obtain \eqref{K}.

\section{Degrees comparable with the order}\label{dense}

Suppose $d/n\to\alpha>0$, so $c_d\to1$. Apply the compactness
construction of Section~\ref{compact} to $\rn$ itself, using
Lemma~\ref{packing}. Use $X,\rho,\mu,f_n$ for this metric limit and
the approximating maps. The convergence of row means and of pair
means holds exactly as before.

\begin{lem}\label{atoms}
Every point of $X$ has mass at least $\alpha$. In particular $X$
is finite, say of size $k\le1/\alpha$. The graph on $X$ joining
distinct points at distance at most $\alpha$ is connected.
\end{lem}
\begin{proof}
Fix $0<r<1$. A maximal $r$-separated set and assignment to nearest
centers give a partition of $V$ into at most $B/r$ sets of
$\rn$-diameter at most $2r$. For a vertex $v$ discard sets containing
fewer than $\sqrt n$ neighbors of $v$. This loses at most
$B\sqrt n/r=o(n)$ neighbors. In a remaining set of $j\ge\sqrt n$
neighbors, choose any one of them, $u$. Send unit flow from $v$
equally to the $j$ neighbors using direct edges. Its energy is
$d/(nj)$. Continue from these neighbors to $u$ by the average of
optimal unit flows, with zero flow for $u$ itself. Each has energy
at most $2r$. The square root of energy is a norm, so the resulting
flow from $v$ to $u$ gives
\[
             \rn(v,u)\le\left(\sqrt{d/(nj)}+\sqrt{2r}\right)^2
                         \le3r
\]
for sufficiently large $n$. This works for every such $u$.
The ball about $v$ thus contains at least $d-o(n)$ vertices.
For $v$ representing $x$ the images lie in the closed ball about
$x$ of radius $4r$ eventually. The closed-set inequality gives it
mass at least $\alpha$, and $r\downarrow0$ gives the atom bound.

If the stated finite graph were disconnected, some nontrivial cut of
$X$ would have every cross distance strictly greater than $\alpha$,
with a fixed positive margin. Every label occurs for large $n$ by
vanishing covering radius. Some original edge crosses the preimage cut
by connectivity, contradicting $\rn(v,u)\le d/n$ on edges and vanishing
distortion.
\end{proof}

Choose a spanning tree on these labels and give every edge length
$\alpha$. It dominates $\rho$ by the triangle inequality and has total
length $(k-1)\alpha\le1-\alpha$. Choose one representative per label,
using the specified start for its label. Corollary~\ref{tour} on a
double traversal gives cost at most $(k-1)\alpha+o(1)$. For fixed
$r>0$ they eventually form a $3r$-net since equal-label distances
tend uniformly to zero. The remaining cost is at most
$2Akr\log(A/(kr))$ by Lemma~\ref{cells} and \eqref{joint}. Take
$r\downarrow0$ to obtain \eqref{full} with $c=1$.

For $u_y$ of \eqref{u}, the vertex $j$ steps along the tree path from
$y$ to $x$ has value at least $(R-j\alpha)_+$. The path has at least
$R/\alpha$ steps. Each vertex has mass at least $\alpha$, giving
\[
        \int u_y\,d\mu\ge\alpha\sum_{j\ge0}(R-j\alpha)_+
                     \ge\int_0^R(R-t)\,dt=R^2/2 .
\]
The last inequality is strict if $R>0$, since the sum uses left
endpoints. This proves \eqref{asym} and \eqref{directed} with $c=1$.

For \eqref{K}, first dominate pair distances by those of the spanning
tree. Use the branch moves from Lemma~\ref{tree} with the atomic
measure to make this a path with the same vertex masses and spacing
$\alpha$, without decreasing the mean. Center an interval of length
$\alpha$ on each vertex, spread $\alpha$ of its mass uniformly on
this interval and keep the excess at its center. The intervals meet
end to end, and the resulting probability dominates length on their
union. Each conditional mean position stays at the original vertex.
Thus by convexity of absolute difference, independent spreading
cannot decrease mean distance. It increases it strictly, since a pair
originally at one vertex has a positive chance of separation. This
also applies for $k=1$. Lemma~\ref{tree} proves \eqref{K} with a
strict inequality at $c=1$.

\section{Proof of Theorem~\ref{main} and the extremal examples}\label{finish}

\subsection{Upper bounds}

Along any sequence with $d\ge3$, we can pass to subsequences as above,
marking any fixed number of extremizing starts and pairs before extraction.
Convergence of row means and pair means transfers \eqref{asym},
\eqref{directed} and \eqref{K} to the graphs up to $o(1)$. The first
two hold uniformly in the poles, since any violating pairs could
themselves be marked. Thus $K/n^2\le c/6+o(1)$,
$\max h\le c/2+o(1)$ and $\max\rn\le c+o(1)$ by \eqref{hit}.
Using \eqref{full} in each line of \eqref{F} gives
\begin{align*}
 2\E_x C/n^2&\le c+\max_y(p_n(y)-p_n(x))+o(1),\\
 2\E_x C^+/n^2&\le c+\max_y\rn(x,y)+o(1).
\end{align*}
The first maximum is at most $c/4+o(1)$ by \eqref{asym}, and is zero
at a maximizer of $p_n$. This proves both the worst-start and best-start
bounds. The second inequality proves the cover-and-return bound.

When $d=2$ the graph is a cycle. At displacement $j$ the mean hitting
time is $j(n-j)$, the solution of the second-difference equation with
zero boundary values at $0,n$ and second difference $-2$.
Summing and dividing by $n$ gives $K=(n^2-1)/6$. When the visited
interval first has $j<n$ vertices the walk is at one end. The next
expansion is exit from $\{1,\ldots,j\}$ started at 1 or $j$, with
mean time $j$ by the same equation on $[0,j+1]$. Thus
$\E_x C=\sum_{j=1}^{n-1}j=n(n-1)/2$. Visiting the vertices in cyclic
order and returning takes mean time $n(n-1)$, an upper bound for
$\E_x C^+$. These satisfy \eqref{upper} with $c_2=1$.

If the error in \eqref{upper} were not uniform, a sequence of graphs
would exceed one of the bounds by a fixed positive amount after
scaling. It would have a subsequence with degree two, fixed degree at
least three or degree tending to infinity, and with $d/n$ convergent.
Each case has just been ruled out.

\subsection{Chains of regular graphs at every admissible order}\label{chains}

We give the constructions also for the degree refinement. Suppose
$3\le d=o(n)$ and $nd$ is even. Define
\begin{equation}\label{bd}
 b_d=\begin{cases}
     d/(d-1)&d\text{ odd},\\
     d/(2(d-2))&d\text{ even}.
 \end{cases}
\end{equation}
The repeating pieces are the necklace blocks of \cite{AF,Zhu} and
the even-degree blocks of \cite{AGII,Zhu}. We specify the ends to
cover all admissible orders. Figure~\ref{fig:cells} shows the two
degrees needed for the maxima over $\mathcal G_n$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\dotvertex}[2]{\put(#1,#2){\circle*{4.5}}}
\newcommand{\diamondcell}{%
 \put(0,0){\line(3,2){18}}\put(0,0){\line(3,-2){18}}%
 \put(18,12){\line(3,-2){18}}\put(18,-12){\line(3,2){18}}%
 \put(18,-12){\line(0,1){24}}%
 \dotvertex{0}{0}\dotvertex{18}{12}\dotvertex{18}{-12}\dotvertex{36}{0}}
\newcommand{\fourcell}{%
 \put(0,0){\line(3,2){18}}\put(0,0){\line(3,-2){18}}%
 \put(18,12){\line(1,0){36}}\put(18,-12){\line(1,0){36}}%
 \put(18,-12){\line(0,1){24}}\put(54,-12){\line(0,1){24}}%
 \put(18,12){\line(3,-2){36}}\put(18,-12){\line(3,2){36}}%
 \put(54,12){\line(3,-2){18}}\put(54,-12){\line(3,2){18}}%
 \dotvertex{0}{0}\dotvertex{18}{12}\dotvertex{18}{-12}%
 \dotvertex{54}{12}\dotvertex{54}{-12}\dotvertex{72}{0}}
\begin{picture}(372,58)
 \put(0,10){\makebox(160,0){\small Cubic, joined by bridges}}
 \put(212,10){\makebox(160,0){\small Quartic, shared terminals}}
 \put(0,39){\makebox(10,0){$\cdots$}}\put(12,39){\line(1,0){20}}
 \put(32,39){\diamondcell}\put(68,39){\line(1,0){24}}
 \put(92,39){\diamondcell}\put(128,39){\line(1,0){20}}
 \put(150,39){\makebox(10,0){$\cdots$}}
 \put(205,39){\makebox(10,0){$\cdots$}}
 \put(220,39){\fourcell}\put(292,39){\fourcell}
 \put(369,39){\makebox(10,0){$\cdots$}}
\end{picture}
\caption{Two successive cells in each chain. Only dots represent
vertices. A cubic cell with one bridge has resistance $2$ per four
vertices. A quartic cell has resistance $5/4$ per five new vertices.}
\label{fig:cells}
\end{figure}

\paragraph{Odd degree.}
Use $q$ copies of $K_{d+1}$ with one edge removed. The two deficient
vertices are the terminals. Link the right terminal of each copy by
one bridge to the next left terminal and join each loose end by a
bridge to a cap. For odd $m\ge d+2$ a cap on $\{0,\ldots,m-1\}$ is
obtained from the $(d-1)/2$ power of the cycle by adding the matching
\[
               \big\{\{j,j+(m-1)/2\}:1\le j\le(m-1)/2\big\}.
\]
The cycle power joins all distinct vertices of circular separation at
most $(d-1)/2$. The matching has larger separation and covers exactly
the nonzero vertices. Vertex zero is deficient by one, repaired by
the bridge. With one cap of size $d+2$ vary the other by adding
$0,2,\ldots,d-1$ vertices to $d+2$. The total order is
$q(d+1)+m_1+m_2$. These choices exhaust the even residues modulo
$d+1$, and $q\to\infty$ since $d=o(n)$.

With prescribed terminal voltages the $d-1$ other vertices are
equipotential by symmetry. The two sets of $d-1$ parallel edges in
series give terminal resistance $2/(d-1)$. With a bridge this is
$(d+1)/(d-1)$ per $d+1$ vertices.

\paragraph{Even degree.}
Each cell consists of four consecutive cliques of sizes $1,2,d-2,1$,
with all edges between consecutive cliques and no other interclique
edges. The interior degrees are $1+1+(d-2)=d$ and $(d-3)+2+1=d$.
The left and right singleton terminals have degrees $2$ and $d-2$.
Identify the right terminal of one copy with the left terminal of the
next. This adds $d+1$ vertices per subsequent cell and gives degree
$d$ at each join. For the electrical calculation the four layers
are equipotential within themselves. Their successive conductances
are $2,2(d-2),d-2$, giving resistance
\[
               \frac12+\frac1{2(d-2)}+\frac1{d-2}
                       =\frac{d+1}{2(d-2)}.
\]

We need caps with a distinguished vertex of degree $d-2$ and $2$,
respectively, and all other degrees $d$. Put $h=d/2$. On $m\ge d+3$
vertices start with the $h$th power of the cycle, labeled modulo $m$.
To decrease the degree at zero by $2r$, with $r=1$ or $h-1$, use
the pairs
\[
                \{i,-(h+2-i)\},\qquad i=2,\ldots,r+1 .
\]
Both positive magnitudes lie between $2$ and $h$. The pairs are
disjoint since $m>2h$ and each list has distinct entries. Their
circular separation is $\min(h+2,m-h-2)>h$. Delete the two edges from
zero to each pair and join its members. The inserted edges are new,
all other degrees are restored, and the original cycle survives.
Identify zero in each cap with its loose terminal. For $d=4$ this
simply replaces the two edges to $\pm2$ by the edge joining them.
The order is $q(d+1)+m_1+m_2-1$. Fix $m_1=d+3$ and let $m_2$ range
from $d+3$ to $2d+3$. All residues occur and $q\to\infty$.

\subsection{A lower bound from two targets}\label{twoends}

Let $a,b$ be the ends of a chain, using the distinguished cap vertices.
The caps have $O(d)$ vertices and uniformly bounded diameter. In the
odd case this follows from the cycle power. In the even case the
nonzero vertices in linear order retain every forward step of size
at most $h$ staying in that order, and zero is adjacent to 1. The
cells also have bounded diameter. Assign positions $s_v$ in $[0,1]$
by putting the caps at 0 and 1 and the successive cells on a mesh
of spacing $1/q$, assigning shared vertices to either incident cell.
Use the cap convention at $a,b$.

Resistance adds in series through each join. Between any pair, replacing
the two partial cells and cap portions by whole cells changes the
unscaled resistance by $O(1)$, by the diameter bounds and the triangle
inequality. More explicitly the number of full periods differs from
$q|s_v-s_w|$ by $O(1)$, and a period has resistance $(d+1)b_d/d$
in both constructions. Since $q(d+1)=n+O(d)$,
\begin{equation}\label{interval}
   \rn(v,w)=b_d|s_v-s_w|+O(d/n)
                         \qquad\text{uniformly in }v,w .
\end{equation}
Grouping each shared terminal with the cell to its left makes the
periods equal in size up to the end correction. Thus the position of a
uniform vertex converges in law to uniform measure on $[0,1]$ by
Riemann sums. The displacement from changing the convention at a
shared terminal is at most $1/q$.

Pass to any subsequence with $b_d\to c'>0$. For a start at position
$t$ the row mean is $c'(t^2+(1-t)^2)/2+o(1)$ uniformly, by integrating
\eqref{interval}. The mean pair distance tends to $c'/3$, giving
$K/n^2\to c'/6$. A walk covering and returning from $a$ has to hit $b$
and come back, with mean cost $\rn(a,b)\to c'$ in scaled units.
By \eqref{hit} and \eqref{volt},
\[
 h(x,a)=c'(t-t^2/2)+o(1),\qquad h(a,b)=c'/2+o(1),\qquad
 \Prob_x(H_a<H_b)=1-t+o(1).
\]
At $H_a$ only a walk that saw $a$ first still needs $b$. Consequently
\begin{equation}\label{twomean}
 \E_x C_{\{a,b\}}
   =h(x,a)+\Prob_x(H_a<H_b)h(a,b)
   =\frac{c'}2(1+t-t^2)+o(1).
\end{equation}
This is a lower bound for the full cover from \emph{every} start.
Its minimum is $c'/2+o(1)$ at the ends and its maximum is
$5c'/8+o(1)$ at positions tending to the middle. Together with the
one-way endpoint mean these prove all five lower bounds. The calculation
uses only convergence to the measured interval indicated in
\eqref{interval}.

For even order $c_d\le3/2$, attained at degree three. For odd order
$d$ must be even, so $c_d=1$, and the quartic chain has $b_4=1$.
The equality $b_d=c_d$ at odd degrees also proves the fixed odd-degree
assertion. This completes the proof of Theorem~\ref{main}.

The end-to-end means recover the hitting constants of Zhu
\cite[Theorem 6.3]{Zhu} for even orders and He \cite[Theorem 1]{He}
for both parities. The chains attain all five bounds simultaneously.
For lines 5 and 6 alone, odd cycles already attain the sharp odd-order
constants, since their mean cover time from every start is $n(n-1)/2$
and $K=(n^2-1)/6$. The latter gives the cycle lower bound used
by He \cite[Theorem 2]{He} on line 6.

\paragraph{A logarithmic scale in the cover argument.}
The time to see both ends is only a lower bound on the time to cover
a finite chain. A walk can reach the far end with a vertex in an
interior cell still unseen. The planar Brownian motion in the proof
of Lemma~\ref{cross} suggests why convergence can be slow. From
fixed radius $r_0$ inside a circle of fixed radius $R_0$, the
probability that its squared radius divided by two falls to $1/n$
before it exits that circle is, for large $n$,
\[
             \frac{\log(R_0/r_0)}{\log(R_0\sqrt{n/2})}
                     \sim \frac{2\log(R_0/r_0)}{\log n}.
\]
This logarithmic decay concerns the limiting local-time model.
Lemma~\ref{cross} uses a fixed mesh and a fixed positive threshold,
so the calculation gives no rate for the cover-time asymptotics.

\appendix
\section{The finite resistance bounds}\label{cuts}

We give proofs of both inputs to Proposition~\ref{network}. The
low-cut decomposition and the kernel estimate follow Zhu
\cite[Lemma 3.5 and proof of Theorem 3.4]{Zhu}. See also Abdi and
Ghorbani \cite{AG}. In fact \cite[Theorem 5.3]{AG} and
\cite[Proposition 6.2]{Zhu} give the stronger bound $m/(d-1)-1$
in (M), even allowing degree $d-1$ at the two terminals. We use the
cut-current inequalities and the dual method of Huang, Liao and Tang
\cite[Lemmas 2.1--2.3 and 4.3]{HLT}, including their quartic
weight assignment. For (E), Huang, Liao and Tang \cite[Lemma 2.7]{HLT}
give the stronger bound $d\max_{s,t} R_H(s,t)<m-278/45$ at every order
for even $d\ge8$. For $m\ge15$ their Lemma 2.6 gives this bound in
degree six and their Theorem 4.11 gives a stronger form of (E) in
degree four. These results cover both order parities. We give a
single argument covering all orders.

\begin{lem}\label{finite}
For a connected simple graph $H$ of order $m$ with minimum degree
at least $d\ge3$,
\[
                        \max_{s,t} R_H(s,t)\le\frac{m-1}{d-1}.
\]
If $H$ is $d$-regular with $d$ even, the upper bound improves to
$(m-1)/d$.
\end{lem}
\begin{proof}
Fix distinct terminals $s,t$ and order the vertices by nonincreasing
potential for unit current from $s$ to $t$. Put $s$ first and $t$
last, as allowed by the maximum principle. Write $g_i\ge0$ for
successive differences of potential. With $S_i$ the first $i$ vertices,
put $q_i=|\partial S_i|$ and
$K_{ij}=|\partial S_i\cap\partial S_j|$ for $1\le i,j<m$. Here
$\partial$ counts crossing edges. Each proper prefix separates the
poles. Each edge crossing it contributes to the current the sum of
all $g_j$ whose cuts it crosses. Therefore
\[
                        Kg=\one,\qquad R_H(s,t)=\sum_{i=1}^{m-1} g_i.
\]
For a block $I$ of indices and a nonnegative vector $w$ on it with
$K_{II}w\ge\one$, symmetry and nonnegativity give
\begin{equation}\label{dual}
     \sum_{i\in I}g_i\le w^TK_{II}g_I\le w^T\one .
\end{equation}
Indeed $K_{II}g_I\le\one$ by dropping the other entries of $g$.
We will partition just the proper indices $1,\ldots,m-1$ into blocks.

\paragraph{Spacing of small cuts.}
Use $q_0=q_m=0$ only as auxiliary values. The $u$ vertices in
$S_{i+u}\setminus S_i$ have total degree at least $ud$ and internal
degree sum at most $u(u-1)$. Their edges to the outside are counted
by the two cuts. Hence
\begin{equation}\label{spacing}
        q_i+q_{i+u}\ge u(d+1-u)
                     \qquad(0\le i<i+u\le m).
\end{equation}
Call a proper index low if $q_i\le d-2$. Two low indices cannot be
at distance $2,\ldots,d-1$, because the right side is then at least
$2(d-1)$. In particular a run of low indices has length at most two.
A cut of size one cannot be at distance $1$ or $d$ from another low
cut either, since $1+(d-2)<d$. Each low index is at distance greater
than $d$ from both auxiliary endpoints by \eqref{spacing}.

For each run start a block at its first index $a$, with $k=q_a$.
Use length $d+1$ for $k=1$ and $d$ otherwise. Successive runs have
their first indices at least $d$ apart, and at least $d+1$ apart
when the first cut has size one. Thus the blocks fit without overlap
and include all low indices. Make each remaining index a singleton.
For such a singleton $w_i=1/q_i\le1/(d-1)$ works, and $w_i\le1/d$
when $H$ is regular of even degree because every cut is even.

\paragraph{Weights on a block.}
Index from offset zero at $a$. For $1\le t\le u$ in the block,
among the first $t$ vertices after $S_a$ there are at most $t(u-1)$
incidences to the first $u$ vertices after $S_a$, and at most $k$
back to $S_a$. All other incident edges go beyond $S_{a+u}$ and cross
both relevant cuts. This proves the symmetric lower bound
\[
 K_{a+t,a+u}\ge D_{tu}:=\big(t(d+1-u)-k\big)_+,\qquad D_{ut}=D_{tu}.
\]
Take $w_0=1/k$ for the diagonal at offset zero. On positive offsets
it suffices to have $Dw_{>0}\ge\one$, where $w_{>0}$ omits offset zero. Use the following
nonzero weights, with the total in the last column including $w_0$.
\[
\begin{array}{ccl}
\toprule
\text{Case}&\text{Positive offsets}&\sum w_i\\
\midrule
 k=1 & w_1=w_d=1/(d-1)& (d+1)/(d-1)\\
 k=2 & w_1=1/(d-2),\quad w_{d-1}=1/(2(d-2)) & 1/2+3/(2(d-2))\\
 (d,k)=(5,3)& w_1=2/5,\quad w_2=w_4=1/5&17/15\\
 (d,k)=(6,3)& w_1=w_3=1/3&1\\
 (d,k)=(6,4)& w_1=1/2,\quad w_4=1/4&1\\
 d\ge7,\ k\ge3 & w_1=1/(d-k),\quad w_3=w_{d-2}=1/(d-2)
               & 1/k+1/(d-k)+2/(d-2)\\
\bottomrule
\end{array}
\]
For $k=1$ the row of offset $t$ receives
$(d-t+t-1)/(d-1)=1$. For $k=2$ it receives
$(d-1-t)/(d-2)+(2t-2)/(2(d-2))=1$. For the next three rows, the
matrices restricted to the displayed columns give the products
\begin{align*}
 \begin{pmatrix}2&1&0\\1&5&1\\0&3&3\\0&1&5\end{pmatrix}
 \frac15\begin{pmatrix}2\\1\\1\end{pmatrix}
 &=\frac15(5,8,6,6)^T,\\
 \begin{pmatrix}3&1\\2&5\\1&9\\0&6\\0&3\end{pmatrix}
 \frac13\begin{pmatrix}1\\1\end{pmatrix}
 &=\frac13(4,7,10,6,3)^T,\\
 \begin{pmatrix}2&0\\1&2\\0&5\\0&8\\0&4\end{pmatrix}
 \frac14\begin{pmatrix}2\\1\end{pmatrix}
 &=\frac14(4,4,5,8,4)^T .
\end{align*}
In the final case the first column covers offset one since
$D_{11}=d-k$. At offsets $2$
and $d-1$, columns $3$ and $d-2$, respectively, have entry
$2(d-2)-k\ge d-2$. For $3\le t\le d-2$ these columns together give
at least $3(d+1-t)-k+3t-k=3(d+1)-2k\ge d-2$ before weighting.

For the last cost, convexity of $1/k+1/(d-k)$ on $[2,d-2]$ bounds it
by its endpoint value $1/2+1/(d-2)$. The resulting upper bound on the total,
$1/2+3/(d-2)$, equals $11/10$ for $d=7$, below the block budget
$7/6$, and is at most one for $d\ge8$. The $k=2$ cost is $5/4$ at $d=4$
and at most one for $d\ge5$. The cost $17/15$ is below $5/4$.
Thus all costs are at most the block length divided by $d-1$.
For regular even $d\ge6$ only even $k$ occur and the cost is at most
one on each block of length $d$. This proves (M) and the indicated
cases of (E) by \eqref{dual}.

\paragraph{The quartic improvement.}
Suppose $H$ is four-regular. Put $p_i=\min(q_i,4)\in\{2,4\}$ for the
proper indices. The symmetric tridiagonal matrix with diagonal $p_i$
and adjacent entry $(p_i+p_{i+1}-4)/2$ is a lower bound entrywise for
$K$. In fact $q_i+q_{i+1}$ counts the four edges incident to the
intervening vertex once and the common edges twice. Truncation can
only decrease the entries.

If all $p_i=4$, use $w_i=1/4$. Otherwise put $1/2$ at each two.
In each run of fours between two twos put $1/4$ at the positive even
offsets from the left two. In the initial and final runs count from
the adjacent two outwards, again putting $1/4$ at even offsets. For
an end run of odd length put $1/8$ at the outermost position. All
other entries are zero. Every interior zero is flanked by entries
each contributing $1/2$, either a two at weight $1/2$ or a four at
weight $1/4$. An outermost $1/8$ receives $1/2$ on its diagonal and
$1/2$ from its neighbor. All remaining positions are covered on the
diagonal. This gives a vector for \eqref{dual} on all proper indices.

If there are $b\ge1$ twos, let $a_0,a_b$ be the end run lengths and
$a_1,\ldots,a_{b-1}$ the numbers of fours between successive twos.
By \eqref{spacing} the end lengths are at least four. Interior lengths
are zero or at least three, with no successive zeros. Thus at least
$\lfloor(b-1)/2\rfloor$ interior lengths contribute two or more to
$\sum_{j=1}^{b-1}\lceil a_j/2\rceil$, so this sum is at least $b-2$.
The weights satisfy
\[
 4\sum w_i=2b+(a_0+a_b)/2+\sum_{j=1}^{b-1}\lfloor a_j/2\rfloor .
\]
Subtracting this from $m-1=b+\sum_{j=0}^b a_j$ gives
$(a_0+a_b)/2+\sum_{j=1}^{b-1}\lceil a_j/2\rceil-b\ge0$.
This proves the remaining case of (E).
\end{proof}

\section{Commute and relaxation times}\label{spectral}

For completeness the method also yields the two known asymptotics
\[
     \max_{\mathcal G_n}\tau^*=(c_*(n)+o(1))n^2,\qquad
     \max_{\mathcal G_n}\tau_2=(c_*(n)/\pi^2+o(1))n^2 .
\]
The stronger results of \cite{HLT,Zhu} and the spectral bounds of
\cite{AG,AGII} were described in Section~\ref{intro}. The commute
assertion follows already by summing the two directed hitting bounds
and using \eqref{interval} for the endpoint pair. The following
proof of the relaxation assertion uses no spectral extremal result.

\subsection{Eigenvectors at sublinear degree}

Take a real mean-zero eigenvector $g_n$ for the smallest positive
eigenvalue of $I-P=L/d$, normalized by $\int g_n^2\,d\mu_n=1$. Then
\[
       e_n=\En(g_n)=n^2/\tau_2,\qquad
                   (n/d)Lg_n=(e_n/n)g_n .
\]
For an upper bound on $\tau_2/n^2$ it suffices to treat subsequences
with $e_n\to e<\infty$. Pairing the eigenvector with the scaled
unit-current voltage $v$ from $x$ to $y$ gives
\[
    |g_n(x)-g_n(y)|=\left|\frac{e_n}n\sum_z g_n(z)v(z)\right|
                         \le e_n\rn(x,y),
\]
since $0\le v\le\rn(x,y)$ and the mean of $|g_n|$ is at most one.
Mean zero and the diameter bound give a uniform bound on $|g_n|$.

For $d=o(n)$, $d\ge3$, use the limit of Section~\ref{compact}.
Taking limits on the net labels and using the displayed Lipschitz
estimate gives uniform convergence along $f_n$ to an $e$-Lipschitz
function $g$ for $\rho$. Weak convergence preserves mean zero and
variance one. Apply Lemma~\ref{tubes} and Proposition~\ref{network}.
As in the proof of \eqref{global}, take intervals $g(W)$ over the
components of $Z$. Their total length is at most $e\HH(Z)$. Enlarge
by $o_n(1)$ to include all corresponding outside and inside-end
values of $g_n$. Collapsing their union by $\psi_I$ changes each value
by at most $e\eta+o_n(1)$ and cannot increase energy. The resulting
values on the finitely many labels have subsequential limits $h(W)$.
By \eqref{inside}, if $\Delta_i=|h([a_i])-h([b_i])|$, then
\[
                        \sum_i\frac{\Delta_i^2}{\ell_i}\le e .
\]
Also $|h(W)-g(z)|\le e\eta$ for $z\in W$ since the collapsed interval
contained $g(W)$.

Keep residual mass at the values $h(W)$ and put the mass $m_i$
uniformly in the linear interpolation parameter on each edge.
Any value so assigned differs by at most $2e\eta$ from the old value
in the same ball, using $\rho\le D$. Boundedness gives variance
$1+O_e(\eta)$ for this new real distribution.

Consider an interval between consecutive distinct vertex values.
The mass density there and the corresponding energy per unit value
are respectively
\[
        a=\sum_{\rm crossing}\frac{m_i}{\Delta_i},\qquad
        b=\sum_{\rm crossing}\frac{\Delta_i}{\ell_i}.
\]
Indeed each nonflat edge contributes its mass and its energy over
a range of length $\Delta_i$. By Cauchy--Schwarz and \eqref{rates},
\[
              ab\ge\left(\sum_{\rm crossing}
                                  \sqrt{m_i/\ell_i}\right)^2\ge1/c .
\]
For the last step there is either a crossing outside $J$ or at least
two in $J$ by the cut parity used in Lemma~\ref{dom}. The increasing
quantile $Q$ on $[0,1]$ is continuous and piecewise affine since the
value intervals have strictly positive density. It is constant on
the portions corresponding to atoms. An interval of values of length
$u$ occupies parameter length $au$ with slope $1/a$, hence contributes
$u/a\le cbu$ to $\int_0^1|Q'|^2$. Summing gives an upper bound $ce$.
The sharp Neumann Poincar\'e inequality on $[0,1]$ gives
\[
                1+O_e(\eta)=\Var(Q)\le ce/\pi^2 .
\]
Here and below variance of a function on $[0,1]$ uses uniform measure.
Letting $\eta\downarrow0$ gives $e\ge\pi^2/c$.

\subsection{Degrees of order \texorpdfstring{$n$}{n}}

Let $d/n\to\alpha>0$ and take a subsequence with fixed degree parity.
The same eigenvector estimate gives a limiting function of variance
one on the $k$ points of Lemma~\ref{atoms}. Thus $k\ge2$ and
$\alpha\le1/2$. Order the points by their values $u_1\le\cdots\le u_k$
and write $b_i=u_{i+1}-u_i$. Put $p=2$ for even degree and $p=1$ for
odd degree. Then
\begin{equation}\label{gapenergy}
                  e\ge\frac p\alpha\sum_{i=1}^{k-1} b_i^2 .
\end{equation}
For each positive gap the preimages on either side give a nontrivial
cut. Choose $p$ distinct crossing edges by connectivity and, for even
degree, parity. In the union of these choices count each edge once.
Along a further subsequence the pattern of shared edges and their
endpoint labels is constant. Its size is bounded by $p(k-1)$.
The limiting drop on an edge is the sum of the nonnegative gaps it
crosses. Its square dominates the sum of the squares for all gaps
for which the edge was chosen. Each conductance tends to $1/\alpha$,
proving \eqref{gapenergy}.

For each successive pair of values take $\alpha/2$ mass from the
vertex at either end. This is possible since each vertex has mass
at least $\alpha$ and is charged at most twice. Replace these two
pieces by a linear interpolation over an interval of length $\alpha$.
Use the excess masses as lengths of constant intervals at their
respective values. In order this gives a continuous function on
$[0,1]$ with unchanged mean. Its variance has decreased by
$\alpha\sum_i b_i^2/6$, since the average of the squared endpoint
values minus the integral of the squared linear interpolation on a
unit interval is $b_i^2/6$. Its derivative energy is
$\sum_i b_i^2/\alpha$. Poincar\'e and \eqref{gapenergy} yield
\[
             1\le \left(\frac1{\pi^2}+\frac{\alpha^2}{6}\right)e/p .
\]
As $\alpha\le1/2$ and $\pi^2<12$, this implies $e\ge2\pi^2/3$
for odd degree and $e\ge\pi^2$ for even degree. For the cycle the
gap is $1-\cos(2\pi/n)$ and $e_n\to2\pi^2$. These estimates and the
handshake identity give the desired upper constants on both orders.

\subsection{Matching test functions}

On the cubic and quartic chains take the potential $u$ with values
zero and one at the ends $a,b$. By \eqref{volt} and \eqref{interval}
it differs from fractional position by $o(1)$ uniformly. Thus
$\cos(\pi u)$ has limiting variance $1/2$. For any level $t\in(0,1)$
avoiding vertex values, summing the current equation over the upper
level set gives
\[
           \sum_{\text{edges crossing }t}\frac nd|\Delta u|
                                 =1/\rn(a,b).
\]
Here $\Delta u$ is the drop across an edge. Integrate against
$\pi^2\sin^2(\pi t)\,dt$. This gives $\pi^2/(2\rn(a,b))$.
On each nonflat edge the mean of the squared derivative of
$\cos(\pi t)$ over the edge's range differs from the square of its
secant slope by $o(1)$ uniformly, since
$\max|\Delta u|\le(d/n)/\rn(a,b)\to0$. The integrated error is
$o(1)\En(u)=o(1)$ as $\En(u)=1/\rn(a,b)$. We have obtained
$\En(\cos(\pi u))=\pi^2/(2c_*(n))+o(1)$. Subtracting the mean does
not change energy. The Rayleigh quotient gives the matching lower
bound on relaxation time.

\section{A sharp bound at prescribed sublinear degree}\label{degree}

\begin{thm}\label{refine}
For $d\ge3$ one may replace $c_d$ in \eqref{upper} by $b_d$ of
\eqref{bd}. The error is uniform in $d$. For every sequence
$3\le d=o(n)$ with $nd$ even, one family of graphs attains all five
bounds up to $o(1)$ after scaling.
\end{thm}

The examples in Section~\ref{chains} and the calculation in
Section~\ref{twoends} give the lower bounds, whether or not $b_d$
converges, by passage to subsequences. For the hitting coordinate,
Zhu \cite[Theorem 6.3]{Zhu} already gives, for $d\ge3$,
\[
                 \max_{x,y}\E_x T_y
                   \le \frac{d(n-1)(n+d)}{2(d-1)} .
\]
For odd $d=o(n)$ division by $n^2$ gives $d/(2(d-1))+o(1)$,
the corresponding bound in Theorem~\ref{refine}. For the hitting
maximum with degree free to vary, Zixuan He \cite[Theorem 1]{He}
proved the sharp leading terms at both order parities. For the
cover-and-return coordinate, Eriksson \cite[Theorems~2 and~3]{ErikssonC} had
already found the limit $b_d$ of the maximum divided by $n^2$ at each
fixed $d\ge3$ and given an additive estimate uniform in $d\ge3$. Together
these give that coordinate of Theorem~\ref{refine}, both the upper bound
with an error uniform in $d$ and its sharpness for every sequence
$3\le d=o(n)$. Our proof is independent. For the Kemeny coordinate,
a note by V\'azquez Velasco \cite{VVc} gives $n^2/4+O(n)$ for the
maximum over cubic graphs. A companion note \cite{VVg} gives an
explicit formula for the maximum at degree $d$ with additive error
$O(n^2d^{-2/3})$, uniformly for $d\ge5$, $n\ge d+1$ and $nd$ even.
When $d\to\infty$ and $d=o(n)$, the leading constants there are
$1/6$ for odd $d$ and $1/12$ for even $d$, the limits of $b_d/6$.
Our proof is independent of these notes. Eriksson
\cite[Theorem~2]{ErikssonK} has independently obtained the Kemeny
coordinate at each fixed odd $d\ge3$ and at $d=4$. For $d\to\infty$,
Eriksson \cite[Proposition~2]{ErikssonK} gives $\limsup K/n^2\le1/6$,
with $1/8$ in place of $1/6$ for even $d$. To our knowledge the
worst-start and best-start cover coordinates of Theorem~\ref{refine}
are new.

Only even $d\ge6$ need an improved upper bound relative to
Theorem~\ref{main}. For this purpose we use the following result
of Abdi and Ghorbani \cite[Corollary 1.2]{AGII} and Zhu
\cite[Theorems 1.1 and 3.6]{Zhu}. For every \emph{fixed} even $d\ge6$,
the smallest positive eigenvalue $\lambda(H)$ of the unit Laplacian
of any connected simple $d$-regular graph of order $N$ satisfies
\begin{equation}\label{input}
                    \liminf_{N\to\infty}N^2\lambda(H)
                              \ge 2(d-2)\pi^2 .
\end{equation}
Abdi and Ghorbani also give the finite inequality
$\lambda(H)\ge4(d-2)(1-\cos(\pi/(N+6d)))$ for every connected
simple $d$-regular graph $H$ of order $N$ with even $d\ge6$
\cite[Lemma~8.1]{AGII}, which implies \eqref{input}.

\subsection{From the spectral asymptotic to a finite resistance bound}

A related sharp two-terminal estimate is due to Abdi and Ghorbani
\cite[Theorem 5.1]{AGII}. For fixed even $d\ge6$ they consider a
connected simple graph of order $m$ with terminal degrees $k,d-l$,
where $k,l\in\{2,d-2\}$, and all other degrees $d$. Their bound is
\[
 R_H(s,t)\le\frac{m-1}{2(d-2)}+\phi(k)-\phi(l),\qquad
 \phi(k)=\frac12\left(\frac1k-\frac1{d-k}\right).
\]
In Lemma~\ref{repeat} both terminals have full degree $d$.

\begin{lem}\label{repeat}
In any connected simple $d$-regular graph $H$ of order $m$, for even
$d\ge4$,
\[
                         R_H(s,t)\le \frac{m}{2(d-2)}
                         \qquad(s,t\in V(H)).
\]
\end{lem}
\begin{proof}
For $d=4$ use Lemma~\ref{finite}. Fix one graph of even degree
$d\ge6$, distinct vertices $s,t$ and $R=R_H(s,t)$. We first choose
edges $su,tv$, with $u\ne t$ and $v\ne s$, whose simultaneous removal
preserves connectivity. Choose $su$ arbitrarily subject to the
restriction. There is no bridge in $H$, since every cut is even.
Any bridge after deleting $su$ must separate $s$ and $u$, since
otherwise reinserting $su$ would leave a bridge in $H$. Therefore
all such bridges lie on any fixed simple path from $s$ to $u$ in
the remaining graph. At most two of them meet $t$. Excluding these
and a possible $ts$ leaves a choice of $tv$.

Take $r$ copies of $H$, indexed $1,\ldots,r$. At each join of $i$
and $i+1$ replace $t_iv_i$ and $s_{i+1}u_{i+1}$ by
$t_i u_{i+1}$ and $v_i s_{i+1}$. Every lost incidence is restored,
the cross edges are distinct with endpoints in different copies,
and each copy remains connected. This produces a connected simple
$d$-regular graph on $rm$ vertices.

Put $a_i=\cos(\pi i/r)$ for $0\le i\le r$. On the original copy $i$
use the harmonic interpolation with values $a_{i-1},a_i$ at $s_i,t_i$.
At a join, $t_i$ and $s_{i+1}$ both have value $a_i$. Hence the new
edges have the same two squared drops as the removed edges, interchanged.
The unscaled energy of the resulting function is
\[
           \frac1R\sum_{i=1}^r(a_i-a_{i-1})^2
              =\frac{2r}R\sin^2\frac{\pi}{2r}
              =\frac{\pi^2+o(1)}{2rR}
\]
for $r\ge2$, using the cosine difference formula. By the maximum
principle all values in copy $i$ differ from $a_i$ by at most $\pi/r$.
The mean tends to zero and the mean square to $1/2$ by Riemann sums.
The squared norm after centering is therefore $(1+o(1))rm/2$.
The Rayleigh principle gives
$\limsup_{r\to\infty}(rm)^2\lambda\le\pi^2m/R$ for these graphs.
Apply \eqref{input} with the one fixed $d$ and let $r\to\infty$ to
obtain the claimed inequality. Since $H$ was arbitrary, the finite
conclusion holds simultaneously for all $m,d$.
\end{proof}

This repeated-copy argument is related to the proof of
\cite[Proposition 6.2]{Zhu}. Here the switches keep the degree even
and preserve the test energy exactly.

\subsection{Sublinear even degree}

Suppose $d=o(n)$ and $d\ge6$ even. Take a subsequence with $d$ fixed
or tending to infinity and write $b=\lim b_d$, $a=\lim d/(d-1)$.
Use Lemma~\ref{tubes} and define $J$ by the two side parities as in
Proposition~\ref{network}, now also for growing $d$. Take
$\ell_i=b m_i$ off $J$ and $\ell_i=a m_i$ on $J$. These assignments
satisfy \eqref{rates} with $b$ in place of $c$ because
$a/b=\lim 2(d-2)/(d-1)\in[1,2]$. The proof of parity is unchanged
since it uses only even degrees. We justify \eqref{inside} with the
new denominators.

Use windows of width $\sqrt{d/n}$ for the radii. The cut integral is
still bounded by $d^2/2$. Thus a chosen ball has at most
$O(d\sqrt{dn})$ missing incidences, so the number $B$ on either side
satisfies $B/d=O(\sqrt{dn})=o(n)$. On $J$ use the two cliques as
before and (M), giving $\ell_i+o(1)$.

Off $J$ the number $B$ at either side is even. For that side take
\[
                       p=d+1+\lceil2B/d\rceil=o(n)
\]
new vertices. List the missing incidences grouped by their old vertex
and join them successively to the new vertices in cyclic order.
Each group has size at most $d<p$, so no edge repeats. The new
vertices receive either $\lfloor B/p\rfloor$ or $\lceil B/p\rceil$
incidences each, at most $d/2$. The residual degrees required on
them differ by at most one, lie in $[0,p-1]$, and sum to the even
number $pd-B$.

To realize these degrees take a simple graph on the $p$ vertices
with $(pd-B)/2$ edges minimizing the sum of squared degrees. Such
graphs exist because the required edge count lies between zero and
$\binom p2$. If one degree exceeds another by at least two, the
higher-degree vertex has a neighbor other than the lower-degree
vertex that is not adjacent to the latter. Moving that edge to the
lower-degree vertex strictly decreases the sum of squares. Thus
the minimizing degrees differ by at most one, so their multiset
is determined by their sum. Relabel to realize the prescribed degrees.

Make these completions separately on the two sides. Keep the connected
component containing the ball. All degrees in it are $d$, its order
is $(m_i+o(1))n$, and extending the function by the two constants
contributes no energy. Lemma~\ref{repeat} bounds scaled resistance
by $b m_i+o(1)$. This proves \eqref{inside}. The rest of the network
comparison and all three arguments in Section~\ref{consequences}
now give the upper bounds with multiplier $b$.

\subsection{The limiting network at positive degree density}

Suppose instead $d/n\to\alpha>0$ with $d$ even, so $b=1/2$. Use the
finite space of Lemma~\ref{atoms}. For $k=1$ all limiting distances
are zero and the one-root estimate gives vanishing cost. For $k\ge2$
label each graph vertex by its image in the finite space. The number
of edges between any two distinct labels is bounded. Indeed the
scaled unit-current potential between representatives of these labels
is asymptotically constant within each label, by vanishing distortion
and its Lipschitz property. Across every edge between them the drop
tends uniformly to their positive limiting distance. Each such edge
has conductance tending to $1/\alpha$ while the total energy remains
bounded.

Pass to a subsequence on which the finitely many counts stabilize.
They define a connected multigraph $M$ on the labels. It is even
since each label has even cut size in the graphs. Give its edges
unit resistance. For any poles $i,j$, sum the scaled current equations
over each label. Internal currents cancel. Along a subsequence the
voltages converge to constants $v_l$ on the labels, with $v_j=0$.
If $m_{lh}$ is the edge count between labels $l,h$, the resulting
equations are
\[
          \frac1\alpha\sum_h m_{lh}(v_l-v_h)
                         =\one_{\{l=i\}}-\one_{\{l=j\}} .
\]
Hence $\rho(i,j)=v_i-v_j=\alpha R_M(i,j)$.

Along an Euler circuit of $M$ the sum of $\rho$-distances is
$\alpha(k-1)$ by the trace proof of Foster's identity, counting
parallel edges separately. Corollary~\ref{tour}, followed by the
finite representative argument of Section~\ref{dense}, gives the
bound $\limsup\max_x F_x(V)\le\alpha(k-1)/2\le1/2$.

For $u_y$ in \eqref{u} the positive gaps between consecutive sorted
values on the $k$ points are at most $\alpha/2$. Indeed $u_y$ is
the unit-current potential from $y$ to $x$ with edge resistances
$\alpha$. Each gap separates the poles, at least two edges cross
its level, and each carries at least the gap divided by $\alpha$ in
the same direction. Their total current is one. This proves also
$\rho(x,y)\le\alpha(k-1)/2$. In decreasing order the values are at
least $(R-j\alpha/2)_+$ for $j=0,\ldots,k-1$, and the omitted terms
of this progression are zero. Thus
\[
            \int u_y\,d\mu\ge\alpha\sum_{j\ge0}(R-j\alpha/2)_+
                         \ge 2\int_0^R (R-t)\,dt=R^2 ,
\]
strictly for $R>0$. This gives \eqref{asym} and \eqref{directed}
with $c=1/2$.

\subsection{Pair sums in a bridgeless multigraph}

For simple graphs the last two bounds below also appear in the cubic
note of V\'azquez Velasco \cite[Section~1, (2) and (3)]{VVc}.

\begin{lem}\label{ear}
In any connected bridgeless multigraph on $k$ vertices with unit edge
resistances,
\[
 \max_{x,y}R(x,y)\le\frac{k-1}2,\qquad
 \max_x\sum_y R(x,y)\le\frac{k(k-1)}4,\qquad
 \sum_{\{x,y\}}R(x,y)\le\frac{k^3-k}{12}.
\]
The last sum is over unordered pairs of distinct vertices.
\end{lem}
\begin{proof}
The first estimate follows from the sorted voltage argument just
given, with $\alpha=1$, since every proper nonempty cut has at least
two edges. Loops can be ignored. Starting at any specified $z$, build
a connected bridgeless subgraph by successively adding paths with
both ends in the current graph and all internal vertices new. The
two ends may coincide. If some vertices are missing, a component of
the complement has at least two boundary edges. Join their endpoints
in that component by a simple path, possibly of length zero, and
include both boundary edges. The added edges lie on a cycle using
an old path if necessary. The enlarged graph remains bridgeless and
has at least one more vertex. Once all vertices are present, adding
any unused edges can only decrease resistance.

Suppose the old graph has $s$ vertices and a path
$x=v_0,\ldots,v_h=y$ adds $r=h-1$ new vertices. Put $p_i=i/h$ and
$a(i)=i(h-i)/h$. Use $R$ for resistance \emph{after} adding the path.
For old $u$ and $1\le i<j\le r$ the identities we need are
\begin{align}
 R(u,v_i)&=(1-p_i)R(u,x)+p_i R(u,y)+a(i)-p_i(1-p_i)R(x,y),
                                                    \label{earold}\\
 R(v_i,v_j)&=a(j-i)+(p_i-p_j)^2R(x,y).\label{earnew}
\end{align}
The first holds also for $i=r$. To see them, work modulo constants
with the energy inner product. Evaluation differences have squared
dual norms given by resistance by \eqref{dir} with equality for the
corresponding voltage. Every function splits into its linear
interpolation on the path retaining its old values, plus a function
zero on the old graph. These subspaces are orthogonal, since the
gradient of the first part is constant along the path and differences
of the second sum to zero. Squared dual norms therefore add. On the
first subspace evaluation at $v_i$ interpolates between $x,y$.
For \eqref{earold} use
$\|(1-p)A+pB\|^2=(1-p)\|A\|^2+p\|B\|^2-p(1-p)\|A-B\|^2$
with the old evaluation differences. They vanish on the second
subspace, so the resistances used are the full new ones. On that
second subspace the old vertices are identified, giving a cycle
of length $h$ whose resistance at separation $i$ is $a(i)$.
This gives the remaining terms in both identities.

First prove the row bound for every graph, by induction along the
construction from $z$. Old resistances cannot increase. The $r$ new
terms in the row of $z$ add at most
\[
         r(s-1)/2+\sum_{i=1}^r a(i)
                =r(s-1)/2+r(r+2)/6
\]
by \eqref{earold} and the old diameter bound. This is smaller than
or equal to the increment of $s(s-1)/4$ on replacing $s$ by $s+r$,
with slack $r(r-1)/12$. This proves the row bound, since $z$ was
arbitrary.

Now induct for the pair sum. Old-new terms add at most
$rs(s-1)/4+sr(r+2)/6$ by the row bound on the old graph at $x,y$.
For new-new terms use \eqref{earnew}, grouping pairs by $l=j-i$.
There are $r-l$ such pairs. The two sums are
\begin{align*}
 \sum_{l=1}^{r-1}(r-l)\left(l-\frac{l^2}{r+1}\right)
     &=\frac{r^3+r^2-2r}{12},\\
 \sum_{l=1}^{r-1}(r-l)\frac{l^2}{(r+1)^2}
     &=\frac{r^2(r-1)}{12(r+1)} .
\end{align*}
Indeed $\sum(r-l)l=r(r^2-1)/6$ and
$\sum(r-l)l^2=r^2(r^2-1)/12$ by the sums of powers up to three.
Multiply the second displayed sum by $(s-1)/2$ to bound the term
involving $R(x,y)$. Subtracting the resulting total increment from
$((s+r)^3-(s+r)-s^3+s)/12$ leaves
\[
                   \frac{(s-1)r(r-1)(r+2)}{24(r+1)}\ge0 .
\]
The one-vertex initial values are zero, proving the last assertion.
\end{proof}

The multigraph in the dense even case is bridgeless by cut parity.
Write the masses as $\alpha\one+v$ where $v\ge0$ has sum
$w=1-\alpha k$. For the constant, mixed and remaining terms use,
respectively, the pair sum, row and diameter estimates of
Lemma~\ref{ear}. Since $\rho=\alpha R_M$,
\begin{align*}
 \iint\rho\,d\mu\,d\mu
 &\le \frac{\alpha^3(k^3-k)}6
       +\frac{\alpha^2w k(k-1)}2+\frac{\alpha w^2(k-1)}2\\
 &\le\frac{(\alpha k+w)^3}6=\frac16 .
\end{align*}
This is \eqref{K} with $c=1/2$. The three bounds now give
Theorem~\ref{refine} by the same use of \eqref{F} and \eqref{hit} as
in Section~\ref{finish}.

\section{Continuity of the two cover times}\label{continuitysec}

Andriopoulos, Croydon, Margarint and M\'enard
\cite[Theorem 6.3 and Lemma 8.1]{ACMM} give convergence results for
cover and cover-and-return times on compact resistance spaces under
hypotheses on the processes and their local times. Their hypotheses include continuity of the limiting paths
and equality of the limiting process's cover time with the infimum
of times at which all its local times are positive.
Here regularity and the $n^2$ time scale allow a direct argument from
the measured metric. It includes finite limiting spaces.

\begin{thm}\label{continuity}
Let $G_n$ be connected simple regular graphs with orders tending to
infinity and specified starts $x_n$. Suppose the marked measured
spaces $(V,\rn,\mu_n,x_n)$ converge to a compact marked measured
metric space. The joint law of $(C/n^2,C^+/n^2)$ converges weakly
and in all mixed moments to a law determined by this limit. The same
limit holds for rate-one continuous-time walk before rescaling.
\end{thm}

\subsection{Uniform approximation by nets}

We claim that for every $r$-net $A$ of $V$ in $\rn$,
\begin{equation}\label{uniformnet}
            F_x(V)-F_x(A)\le\omega(r),\qquad
                        \lim_{r\downarrow0}\omega(r)=0
\end{equation}
uniformly over the graphs and starts. The costs are uniformly bounded
by \eqref{F}, Lemma~\ref{packing} and Theorem~\ref{main}, enlarging
the bound for finitely many small orders. Suppose a sequence of nets
with radii $r_j\downarrow0$ has residual bounded below by some $a>0$.
Their graph orders must tend to infinity on a subsequence since among
bounded orders there are finitely many positive intervertex distances.
Pass to a subsequence with $d/n$ convergent.

If $d/n\to0$, Section~\ref{compact} and Proposition~\ref{transfer}
give sets $S_n$ of bounded size with
$F_x(V)-F_x(S_n)\le a/2$ eventually. This use of \eqref{residual}
does not assume a bound on tours. If $d/n$ has positive limit,
one representative per point of Lemma~\ref{atoms} gives the same
conclusion by the cell estimate in Section~\ref{dense}. But each
point of $S_n$ can be added to the given net for cost at most $r_j$
by using a nearest net point twice in \eqref{ins}. Thus
\[
       F_x(V)-F_x(A)\le F_x(V)-F_x(A\cup S_n)+|S_n|r_j
                      \le a/2+|S_n|r_j ,
\]
a contradiction. This proves \eqref{uniformnet}. By \eqref{times}
it bounds the mean error in each clock in the original coupling.

\subsection{First entrance into a set of marked points}

Work first in continuous time. Fix distinct marks of the limiting
metric space, including the limiting start, and take representatives
with the prescribed start. For large $n$ all representatives are
distinct. Let $B$ be a nonempty subset of these marks, using the same
letters for their representatives. We show convergence of the joint
law of $(H_B,X_{H_B})$ from each marked start.

Choose $b\in B$, write $J=B\setminus\{b\}$ and put
\[
      g(v,w)=\tfrac12\big(\rn(v,b)+\rn(w,b)-\rn(v,w)\big),\qquad
      M=g(J,J).
\]
In this appendix kernels at finite $n$ are written without subscripts
when the graph is clear. By \eqref{green} with $s=1$, $g$ gives mean
local time before $H_b$. Equivalently it is the Green kernel relative
to $\mu_n$, since $L_w$ is elapsed occupation time times $n$.
It is also the inverse of the scaled Laplacian grounded at $b$ on the
nonboundary vertices. In particular $M$ is positive definite when
$J$ is nonempty.

We need bounded inverses as $n$ varies. Minimize energy with prescribed
values on $B$, eliminating one other vertex at a time. If the incident
conductances are $c_i$ and neighboring values $t_i$, the minimum of
$\sum_i c_i(u-t_i)^2$ is at $u=\sum_i c_i t_i/\sum_i c_i$ and equals
$\sum_{i<j}c_ic_j(t_i-t_j)^2/\sum_i c_i$. This yields a network on
$B$ with nonnegative conductances and preserves pair resistances
there by the Dirichlet principle. Its Laplacian grounded at $b$ is
$M^{-1}$. Indeed solving the grounded current equations with sources
only on $J$ gives potentials $M$ times the vector of currents on $J$,
and the eliminated equations are precisely the minimization conditions.
Each individual conductance in the reduced network is at most the
reciprocal of its pair resistance by the direct edge bound.
The limit marks have positive mutual distances and their number is
fixed. Thus all entries of $M^{-1}$ are bounded. Since $M$ converges,
the identity $MM^{-1}=I$ then implies invertibility of the limit and
convergence of its inverses.

Write $h_i(v)=\Prob_v(X_{H_B}=i)$ for $i\in B$. Stopping the occupation
of points in $J$ at $H_B$ gives $g(v,J)=h_J(v)M$, since no positive
occupation at those points is possible before this stop. Consequently
\[
             h_J(v)=g(v,J)M^{-1},\qquad
             h_b(v)=1-\sum_{i\in J}h_i(v).
\]
Subtract the mean occupation after the stop from $g$ to get
\[
            g_B(v,w)=g(v,w)-g(v,J)M^{-1}g(J,w)
\]
for the kernel killed at $B$. Empty $J$ means zero correction.
The kernels and entrance probabilities therefore converge uniformly
along the approximating maps to continuous functions determined by the
limit metric and the marks.

Let $G_B$ denote integration against $g_B$ with respect to $\mu_n$.
For each $j\ge0$,
\begin{equation}\label{mom}
  \E_v[H_B^j\one_{\{X_{H_B}=i\}}]=j!\,(G_B^j h_i)(v).
\end{equation}
For $j=0$ this is the definition. For positive $j$ use
$H_B^j=j!\int_{0<t_1<\cdots<t_j<H_B}dt_1\cdots dt_j$.
At $t_j$ the conditional entrance probability is $h_i(X_{t_j})$.
Integrating the successive gaps with the killed semigroup then
applies $G_B$ once per gap. This also covers a start in $B$.
Each right side converges, by uniform convergence of the integrands
and weak convergence of the product measures in these fixed finite
integrals. Since $0\le g_B\le g\le3$, the moments summed over $i$
are bounded by $j!3^j$. In particular a common exponential moment
exists for any positive parameter below $1/3$. This gives tightness,
uniform integrability of each power and determination of each
entrance-time subprobability by its moments. Hence the joint laws
converge.

\subsection{Finishing the proof of Theorem~\ref{continuity}}

For a fixed finite target set including the start, remove the start
from the list of unseen targets. Hit that list for the first time,
recording the duration and the target reached. Remove it and repeat
until the list is empty. Then hit the starting vertex once more,
allowing a zero duration there. For each specified order of discoveries
the joint subprobability of these successive durations is the product
of the entrance-time subprobabilities just computed, by the strong
Markov property. This formulation also handles orders whose
probabilities tend to zero. Sum the durations up to the last discovery
for the first clock and include the last return for the second. Finite
products, continuous summation and the finite sum over discovery orders
give joint weak convergence. For the singleton start both clocks are zero.

For an arbitrary $\delta>0$ choose a finite $\delta$-net of the limit
including its start. Its representatives form a $2\delta$-net for
large $n$. For a bounded $1$-Lipschitz test function on pairs with
the sum metric, \eqref{times} and \eqref{uniformnet} bound the error
in expectation by $2\omega(2\delta)$. The expectations for fixed nets
have limits determined solely by the marked measured space. Letting
$\delta\downarrow0$ shows that all subsequential limits agree, also
across two sequences with the same limit space.

For tightness and moments, from any present state the scaled mean
time to cover from scratch and then hit the original start is bounded
by an absolute constant $M_0$. This follows from the bounds for cover
and hitting in Theorem~\ref{main} and finiteness at bounded orders.
This fresh task suffices regardless of the history. Conditional Markov
inequality at times $2jM_0$ and iteration give
$\Prob(C_V^+>2jM_0)\le 2^{-j}$ in continuous time. The same argument
in discrete time with blocks of $\lceil2M_0n^2\rceil$ steps gives a
uniform exponential tail in scaled units. This proves tightness and
uniform integrability of all mixed powers. Finally, given a discrete
clock of $N$ steps, the corresponding continuous time is the sum of
$N$ independent mean-one exponential variables. The mean square
difference of the scaled clocks is $\E N/n^4=O(n^{-2})$ for each
clock. Coupling both with the same waits proves the joint statement
also in discrete time.
\hfill$\square$

\section{Near maximizers and the limiting cover law}\label{rigidsec}

We now describe the sense in which a long chain is forced by near
equality. The geometry used here records resistance and the uniform
vertex measure. It need not determine the individual edges of a graph.

\begin{thm}\label{rigidity}
Consider a sequence with $d\ge3$, $n\to\infty$ and with one of the
two multipliers $c_d$ of Theorem~\ref{main} or $b_d$ of
Theorem~\ref{refine} converging to $b$. Use the same choice throughout
the sequence. The following are equivalent.
\begin{enumerate}
\item[\rm(i)] $\max_x\E_x C^+/n^2\to b$.
\item[\rm(ii)] $\max_{x,y}h(x,y)\to b/2$.
\item[\rm(iii)] $\max_{x,y}\rn(x,y)\to b$.
\item[\rm(iv)] The measured resistance spaces converge to $[0,1]$
with metric $b|s-t|$ and uniform probability.
\item[\rm(v)] $\max_x\E_x C/n^2\to5b/8$.
\end{enumerate}
Each implies $Q(G)/n^2\to b v_*$. For starts tending to $t$ in (iv),
the limiting pair of clocks is the time to visit both ends and the
total time to do so and return to $t$ for reflecting Brownian motion
on $[0,1]$ with generator $b^{-1}d^2/ds^2$ started at $t$.
\end{thm}

\begin{proof}
We use \eqref{full}, \eqref{asym}, \eqref{directed} and \eqref{K}
with multiplier $b$ in the limit. Their proofs apply along every
further subsequence with degree fixed or divergent and $d/n$
convergent, using Appendix~\ref{degree} for the sharper choice.
Once more we may mark extremizing vertices.

\paragraph{From the first three conditions to the metric limit.}
By the second line of \eqref{F},
$2\E_x C_V^+\le F_x(V)+\diam(V,\rn)$. Both terms on the right are
at most $b+o(1)$, so condition (i) forces the diameter to approach $b$. Condition (ii) forces (iii) by the squared deficit in
\eqref{directed}. Conversely a walk from a pole covering and returning
must visit the other pole and return, and at least one directed
hitting mean is at least half the commute. This proves (i) and (ii)
from (iii) by the upper bounds. Clearly (iv) implies (iii).

Suppose (iii) holds. A subsequence with $d/n\to\alpha>0$ is impossible.
For limiting multiplier one, Lemma~\ref{atoms} and the spanning tree
give diameter at most $1-\alpha$. For limiting multiplier $1/2$ the
even network in Appendix~\ref{degree} gives diameter at most
$(1-\alpha)/2$. In the sublinear case take a limit as in
Section~\ref{compact}, with $x,y$ representing poles at distance $b$.
Include $x,y$ and any further points $z,w$ among the marks in the
network construction. Put $m_J=\sum_{i\in J}m_i$.

Before the circles are cut in Section~\ref{consequences}, the
resistance between any two lifts is at most the sum of the lengths
off $J$ plus a quarter of the lengths on $J$. Indeed a route in the
tree of circles traverses each circle at most once and its contribution
is at most $\max_{0\le t\le L}t(L-t)/L=L/4$. Therefore
\[
 b-2\eta\le R_M([x],[y])
       \le\sum_{i\notin J}\ell_i+\tfrac14\sum_{i\in J}\ell_i
       \le b(1-m_J)+bm_J/2 .
\]
Here one can take any occurrences of the two labels, independently of
the mass allocation. We get $m_J\le4\eta/b$. Thus total length is
at most $b+4\eta$ by \eqref{rates}. A simple path from $[x]$ to $[y]$
has length at least $b-2\eta$, leaving total length at most $6\eta$
outside the path. Every other label can reach the path using only
such edges, with length at most $6\eta$.

Choose points of attachment to the path for $[z],[w]$, and write
$s_z,s_w$ for their path distances from $[x]$. By \eqref{global}
and the path bounds,
\[
             \rho(x,z)\le s_z+O(\eta),\qquad
             \rho(y,z)\le b-s_z+O(\eta).
\]
Since their sum is at least $b$, both are equalities up to $O(\eta)$.
The same holds for $w$. In particular
\[
 |\rho(x,z)-\rho(x,w)|\le\rho(z,w)\le|s_z-s_w|+O(\eta)
                  \le|\rho(x,z)-\rho(x,w)|+O(\eta).
\]
Let $\eta\downarrow0$. The coordinate $\rho(x,\cdot)$ induces an
isometry of $X_\rho$ onto $[0,b]$, since its image is connected and
contains both extremes. By Lemma~\ref{dom} its law dominates length
divided by $b$ and therefore equals it, since both have mass one.
Rescale the coordinate by $1/b$. Every subsequence has a further
subsequence with this same measured limit, proving (iv). Explicitly,
the infimum over maps to the stated interval of the sum of distortion,
covering radius and a metric for weak convergence of image probabilities
must tend to zero, or a subsequence would contradict the conclusion.

Under (iv) the argument of Section~\ref{twoends} gives all five lower
bounds. In particular it gives (v), and the upper bounds yield the
assertion about $Q(G)$.

\paragraph{Worst-start cover forces the same diameter.}
Assume (v). Pass to a subsequence with worst starts $x_n$ converging
to $x$ in the resistance limit. In the sublinear case work on the
metric quotient. Write $Y_n$ for the last discovery. By \eqref{F}
and \eqref{full},
\[
   \liminf_n \E_{x_n}\big[p_n(Y_n)-p_n(x_n)\big]
                \ge 2(5b/8)-b=b/4 .
\]
By \eqref{asym} the integrand is at most $b/4+o(1)$ uniformly.
Along a subsequence the images of $Y_n$ converge in law by compactness,
and uniform convergence of the row means shows that the limiting law
is supported on
\[
                   Y=\{y:p(y)-p(x)=b/4\}.
\]
This set is nonempty. For every $y\in Y$, equality in \eqref{asym}
requires $R=\rho(x,y)=b/2$ and $\int u_y\,d\mu=R^2/(2b)$ with $u_y$
as in \eqref{u}. The strict left-sum inequalities at positive degree
density in Section~\ref{dense} and Appendix~\ref{degree} rule out
that case.

By Lemma~\ref{dom} the law of $u_y$ dominates length divided by $b$
on $[0,R]$. That part already accounts for the whole first moment.
The remaining mass $1/2$ must be at zero. Suppose $y,z\in Y$ have
$\rho(y,z)<b$. Then $u_y(z)=u_z(y)=R-\rho(y,z)/2>0$. We have
\begin{equation}\label{zero}
                   u_z(v)\ge\frac{u_y(v)}R\,u_z(y)
                                   \qquad(v\in X_\rho).
\end{equation}
Indeed on the finite graphs the event of reaching $y$ before $x$
and then $z$ before $x$ implies hitting $z$ before $x$. Its probability
is the product of two first-hit probabilities by the strong Markov
property. Use representatives, apply \eqref{volt} with poles $y,x$
and $z,x$, and take limits. This proves \eqref{zero} since both pole
distances tend to $R$. Interchanging $y,z$ shows that their voltages
have the same zero set. Hence $\max(u_y,u_z)$ has mass $1/2$ at
zero, is $1$-Lipschitz, and has range $[0,R]$. By Lemma~\ref{dom}
its law too is determined, as the required continuous part already
has mass $1/2$. The maximum has the same expectation as each voltage,
so the two agree almost everywhere. They are continuous and the
measure has full support on the quotient. They therefore agree at
$y$, forcing $\rho(y,z)=0$. Two distinct members of $Y$ would
consequently give (iii).

To exclude a singleton $Y=\{y\}$, take representatives $y_n$ and
fix $0<r<1$. The last discovery lies in the closed $\rn$-ball $W_n$
of radius $r$ about $y_n$ with probability tending to one. On that
event the full cover finishes no later than the first hit of $y_n$
followed by covering $W_n$ from scratch. Indeed this latter procedure
has visited the last-discovered vertex by its completion. The expected
duration of the additional task, without conditioning on the event,
is at most $Ar\log(A/r)$ by Lemma~\ref{cells} applied to $W_n$ with
one root and the strong Markov property. On the complementary event
the contribution of $C_V$ to its mean is $o(1)$ by Cauchy--Schwarz
and the uniform second moment in Appendix~\ref{continuitysec}. Thus
\[
             \limsup_n\E_{x_n}C_V\le b/2+Ar\log(A/r)
\]
using the hitting bound. Let $r\downarrow0$ to contradict (v).
Every extracted limit has diameter $b$, proving (iii) along the
original sequence.

\paragraph{Identification of the two clocks.}
Choose representatives $a_n,z_n$ of the ends in (iv). For $A=\{a_n,z_n\}$
the singleton identity followed by \eqref{margid} and \eqref{volt}
gives the exact formula
\[
 F_x(A)=\tfrac12\big(\rn(x,a_n)+\rn(x,z_n)+\rn(a_n,z_n)\big)
                    =b+o(1)
\]
uniformly in $x$. This includes $x\in A$. By \eqref{full} and
\eqref{times} replacing all targets by $A$ changes both clocks by
$o(1)$ in mean. If the starting point tends to an endpoint, use
just the opposite endpoint as the target, since its singleton cost
tends to $b$. This keeps all distinct limiting marks separated.

For a single target $r$ the limiting kernel in
Appendix~\ref{continuitysec} is
\[
                       g_r(s,v)=\tfrac b2
                  \big(|s-r|+|v-r|-|s-v|\big).
\]
This is the Green kernel for the reflecting diffusion killed at $r$.
Indeed it vanishes at $s=r$ and between $r$ and $v$ it varies linearly
with slope of magnitude $b$. Beyond $v$ it is constant up to the
reflecting end, and on the opposite side of $r$ it is zero. Thus for
continuous $f$, integration against $f(v)\,dv$ gives the solution
of $-u''/b=f$ on each side of $r$, with $u(r)=0$ and Neumann condition
at each unabsorbed end. The same description applies to an endpoint
target. The stopped diffusion formula for this solution gives the
expected occupation integral up to hitting $r$. For example, first
use $f=1$ and stop also at a deterministic time to bound the mean
hitting time by the bounded nonnegative solution. Let that time
increase to infinity and then apply the formula to general $f$.

For several targets, the harmonic entrance functions have the same
kernel formula as in Appendix~\ref{continuitysec}. They have the
prescribed boundary values by matrix inversion, are affine between
targets and have zero derivative at unabsorbed ends, which determines
them uniquely. Stopping at the first target subtracts the same
post-entrance Green kernel. Formula \eqref{mom} therefore gives the
diffusion entrance laws, including their joint times and locations.
The successive hits have the limiting law in Theorem~\ref{continuity}.
By path continuity visiting both ends covers the interval.
\end{proof}

For clarity, write $(U,V)$ for the limiting pair of times, and set
$p=\sqrt{b\lambda}$, $q=\sqrt{b\nu}$ for $\lambda,\nu\ge0$. Then
\begin{equation}\label{transform}
 \E e^{-\lambda U-\nu(V-U)}=
 \frac1{\cosh p}\left(
 \frac{\sinh((1-t)p)}{\sinh p\,\cosh((1-t)q)}
 +\frac{\sinh(tp)}{\sinh p\,\cosh(tq)}\right).
\end{equation}
Use continuity at $p=0$. Indeed the transform of the first exit time
weighted by exit at zero solves $f''=p^2f$ with $f(0)=1$, $f(1)=0$,
giving $\sinh((1-t)p)/\sinh p$. Interchange the endpoints for exit at
one. A subsequent crossing with reflection at its starting end has
transform $1/\cosh p$, by solving the same equation with derivative
zero at that end and value one at the opposite end. The final return
from one to $t$ has transform $1/\cosh((1-t)q)$ by the reflected
equation on $[t,1]$. From zero it has transform $1/\cosh(tq)$.
Multiplication on the two exit events yields \eqref{transform}.

\subsection{Equality for Kemeny's constant}

For each fixed odd $d\ge3$ and for $d=4$, the equivalence of
$K/n^2\to b_d/6$ with condition (iii) of Theorem~\ref{rigidity}
and the resulting interval limit in (iv) also follow from
Eriksson \cite[Proposition~1]{ErikssonK}.

\begin{cor}\label{Krigid}
With the multiplier $c_d$ of Theorem~\ref{main}, for $d\ge3$ the
conditions in Theorem~\ref{rigidity} are also equivalent to
$K/n^2\to b/6$. With $b_d$ of Theorem~\ref{refine} this equivalence
holds at every fixed degree $d\ge3$.
\end{cor}
\begin{proof}
Only the implication from equality for $K$ to (iii) remains. With
the first multiplier and $d/n\to\alpha>0$ the strict pair inequality
in Section~\ref{dense} excludes equality. At fixed degree the case
$d=o(n)$ is automatic. We need a distributional version of
Lemma~\ref{tree} in the sublinear case.

If a probability on a finite metric tree dominates length divided
by $b$, and $D_T$ is the distance of two independent samples, then
\begin{equation}\label{tail}
                 \Prob(D_T>s)\le(1-s/b)_+^2\qquad(s\ge0).
\end{equation}
On a combinatorial tree with $N$ vertices at most $(N-j)(N-j+1)/2$
unordered pairs have distance at least $j$ for $1\le j\le N$.
Remove a leaf and induct on $N$, with zero pairs for $j\ge N$.
At most $N-j$ qualifying pairs use the leaf, because if any does,
the first $j$ vertices on a path to such a partner, including the
leaf, are closer than $j$. The other pair distances do not change,
and adding $N-j$ to the preceding bound gives the claim.

To pass to a metric tree, replace each edge of length $h$ by
$\lfloor Nh/b\rfloor$ edges of length $b/N$. For large $N$ they all
survive. The total number used is at most $N$ since the total original
length is at most $b$. Use the remaining edges up to $N$ for new leaves
of length $b/N$ attached at mesh vertices. The mass to be approximated
by the leaves is the excess measure over length divided by $b$.
Indeed the number of spare edges divided by $N$ tends to its total
mass. If this mass is positive, approximate the normalized excess by
empirical probabilities on the mesh with that many points, allowing
repetitions. For instance first partition the original tree into
finitely many sets of small diameter, round the mass counts within
one per set with the correct total, and use a nearby mesh vertex in
each part. Let the partition diameter tend to zero slowly so the
ratio of the number of parts to the number of new leaves tends to zero.
For zero excess
any placements suffice. The original subdividing vertices supply
length divided by $b$ by Riemann sums. Thus the uniform law on the
$N+1$ vertices projects weakly to the desired probability, taking
each leaf to its attachment and each mesh to equal subdivisions of
the original edge. Writing $m$ for the number of original edges, the projection has
distance distortion at most $(2+m)b/N$, allowing one rounding error
on each edge and a new leaf at either end. Apply the finite bound to two
uniform vertices with $j=\lfloor Ns/b\rfloor+1$ and count both orders.
The resulting upper bound tends to $(1-s/b)_+^2$ for $s<b$, and
distances never exceed $b$. The open-set inequality for weak
convergence proves \eqref{tail}.

Return to the circle construction in Section~\ref{consequences} with
$c$ there replaced by $b$. In the cases of the corollary there is a
fixed $\delta>0$ with $1/\theta\ge1/2+\delta$. Indeed for $c_d$ we
have either $\theta=1$ or $\theta=d/(d-1)$ at a fixed even degree.
For the sharper choice at fixed even $d$ the ratio is
$\theta=2(d-2)/(d-1)<2$. Take independent original samples and put
$D=\rho(z,w)$. The condition on $K$ gives $\E D=b/3$. In the notation
of \eqref{proj}--\eqref{cutmean},
\[
    D\le A+B+4\eta,\qquad D_0\ge A,\qquad
    \E[D_0\mid z,w]\ge A+(1+2\delta)B .
\]
As $\E D_1\le b/3$ and $\E|D_1-D_0|\le8b\eta$, these inequalities
give $2\delta\E B\le(4+8b)\eta$ and
$|\E D_0-\E D|=O(\eta)$. Also
$\E(D-D_0)_+\le4\eta+\E B$. Expressing the mean absolute difference
as twice this positive part plus $\E D_0-\E D$ shows
$\E|D-D_0|=O(\eta)$, hence $\E|D-D_1|=O(\eta)$.

Conditional on each cut realization $D_1$ satisfies \eqref{tail}.
Let $\eta\downarrow0$. For any $\eps>0$,
$\Prob(D>s)\le\Prob(D_1>s-\eps)+\Prob(|D-D_1|>\eps)$, so $D$
inherits the tail bound by then sending $\eps\downarrow0$. Its mean
$b/3$ equals the integral of the upper bound in \eqref{tail}. The
two tails therefore coincide almost everywhere and by right
continuity everywhere. In particular distances arbitrarily close to
$b$ occur with positive probability. The limiting diameter is at
least $b$ and was already bounded by $b$. This proves (iii).
\end{proof}

\subsection{Two other limiting geometries}

\paragraph{A ring for increasing even degrees.}
Let $d\to\infty$ through even degrees and $q\to\infty$. Take a ring
of $q$ copies of $K_{d+1}$ minus an edge, joining right to next left
terminal by single edges cyclically. This is $d$-regular with
$n=q(d+1)$. Between left terminals the network reduces to a circle
whose scaled length is
\[
              \frac dn\,q\left(1+\frac2{d-1}\right)=\frac d{d-1}.
\]
Every vertex lies within $O(d/n)=o(1)$ of the left terminal of its
own copy. The terminals are equally spaced and equally weighted by
the corresponding block masses. Thus at fractional separation $s$
the limiting resistance is $s(1-s)$ by parallel addition. Its
diameter is $1/4$ and its mean is $\int_0^1s(1-s)\,ds=1/6$. Hence
$K/n^2\to1/12$, attaining the refined bound with $b=1/2$ without
attaining diameter $b$.

\paragraph{Three arms for the best start.}
Take a central vertex and attach by bridges three identical arms,
each a chain of $r$ cubic necklace cells closed by a fixed end cap.
Every degree is three. Mark one tip in each cap at corresponding
vertices. As $r\to\infty$, series addition as in \eqref{interval}
gives three arms of scaled length $b/3$ each, with $b=3/2$, carrying
uniform length mass after normalization. The limiting diameter is
$2b/3$. For tips $A,B,D$, symmetry and \eqref{hit} give
$h(A,B)=h(D,B)=b/3+o(1)$. From $A$ the chance of seeing $D$ before
$B$ is $1/2$ by exchange symmetry. Stopping on first reaching either
$B$ or $D$ gives
\[
           \E_A H_{\{B,D\}}=h(A,B)-\tfrac12 h(D,B)=b/6+o(1).
\]
It then costs another $b/3+o(1)$ in expectation to see the third tip.
From every start the first tip hit still leaves this same expected
task. Therefore the best-start expectation divided by $n^2$ is at
least $b/2+o(1)$, and Theorem~\ref{main} gives equality to leading
order. Thus best-start extremality permits a branch point even in
degree three.

\end{document}